\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx,xcolor,microtype,needspace}
\usepackage[noadjust]{cite}
\usepackage[margin=0.93in]{geometry}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{patterns,arrows.meta,shapes.geometric}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\definecolor{failsK}{RGB}{204,58,52}
\definecolor{unknownK}{RGB}{224,226,230}
\definecolor{holdsK}{RGB}{34,139,74}
\definecolor{priorK}{RGB}{152,202,166}
\definecolor{archBlue}{RGB}{36,92,158}
\definecolor{archTeal}{RGB}{20,126,118}
\definecolor{archAmber}{RGB}{192,110,18}

\hypersetup{
  pdftitle={One Real Signal Reveals the Sharp Thermodynamic Cost of Stochastic Clocks},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]

\newtheorem{corollary}{Corollary}[section]
\theoremstyle{definition}

\theoremstyle{remark}

\newtheoremstyle{breakstyle}
  {6pt plus 2pt minus 1pt}{6pt plus 2pt minus 1pt}
  {\itshape}{}
  {\bfseries}{.}
  {\newline}{}
\theoremstyle{breakstyle}
\newtheorem*{conjecturemain}{Conjecture 8.1: Exact Global Intercept $C_* = 1/2$}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diverg}{div}
\DeclareMathOperator{\impart}{Im}
\DeclareMathOperator{\repart}{Re}
\renewcommand{\Im}{\impart}
\renewcommand{\Re}{\repart}

\title[Thermodynamic Cost of Stochastic Clocks from One Real Signal]{One Real Signal Reveals the Sharp Thermodynamic Cost of Stochastic Clocks}
\author[Dave Goel]{Dave Goel\\[6pt]\normalfont\footnotesize\NoCaseChange{First version: December 13, 2026. This version: December 13, 2026.}}
\subjclass[2020]{Primary 82C35, 60J27; Secondary 60J60, 82C31, 92C40}
\keywords{entropy production rate, stochastic oscillations, power spectral density, Markov jump processes, overdamped Langevin diffusions, thermodynamic uncertainty}

\begin{document}

\begin{abstract}
We establish sharp asymptotic dissipation coefficients and finite-cost bounds for stationary continuous-time Markov processes on standard Borel spaces with strongly continuous $L^2(\mu)$ semigroups, all-even state variables, and endpoint reversal divergence rate bounded by $\sigma$, inferred solely from a single bounded real readout $f(X_t)\in[-1,1]$. First, without subtracting short-time diffusivity $-2C'(0^+)$, we prove $\omega S(\omega)/2 \le (4/\pi^2)(\sigma/\omega) + C_0$ with $C_0 = \max_{0\le u\le\pi/2} 2(1+2u/\pi)\cos u \approx 2.316921$, yielding the optimal law $\sigma \ge (\pi^2/8 - o(1))\omega^2 S(\omega)$ across all fixed variances $V\in(0,1]$ even on continuous-diffusion binary switches where $-2C'(0^+)=+\infty$. Second, from one period $T=2\pi/\omega$ of $C(t)$ alone, four witnesses recover up to $(2-o(1))V\omega^2/\gamma$ for clean damped cosines uniformly as $V\to 0$ and remain positive down to low quality factors. Third, we prove concavity and an equilibrium slope contrast ($1/4$ local vs.\ $4/\pi^2$ global) for the frontier, bracketing the optimal intercept in $[1/2, 2.316922]$. Finally, three equilibrium examples delimit the scope under inertia or quantum coherence.
\end{abstract}

\maketitle

\section{Introduction and summary of main results}\label{sec:intro}

Coherent biochemical, molecular, and physical clocks operate far from thermodynamic equilibrium, expending free energy at a stationary entropy production rate $\sigma > 0$ to maintain phase coherence against thermal fluctuations \cite{OSB22,Shi26}. Oberreiter, Seifert, and Barato \cite{OSB22} conjectured a universal spectral dissipation--coherence tradeoff relating $\sigma$ solely to the leading nonstationary oscillatory eigenpair $\lambda = -\gamma + i\omega$ of a Markov generator ($\sigma\gamma/\omega^2 \ge 1$ in the oscillatory regime). Explicit constructions by Jason \cite{Jas26}, Shiraishi \cite{Shi26}, and Newton \cite{New26} disproved this eigenvalue-only bound: Shiraishi \cite{Shi26} constructed Markov jump chains with finite coherence $\omega/\gamma$ and vanishing dissipation $\sigma \to 0$ by localizing the oscillatory mode on a rare active layer, while Newton \cite{New26} demonstrated violation even in uniform-stationary coupled rings ($\sigma\gamma/\omega^2 = 0.9936085 < 1$ in a certified $32$-state network).

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  name=axA,
  at={(0,0)},
  width=13.2cm, height=5.8cm,
  scale only axis,
  xmode=log,
  xmin=400, xmax=750000,
  ymin=-2.55, ymax=2.72,
  xtick={512, 2048, 8192, 32768, 131072, 524288},
  xticklabels={$512$, $2{,}048$, $8{,}192$, $32{,}768$, $131{,}072$, $524{,}288$},
  ytick={-2.1911, -1.5899, -1.0474, -0.4407, 0, 1.0, 2.0},
  yticklabels={$-1000$, $-300$, $-100$, $-25$, $0$, $+50$, $+100$},
  xlabel={Discretization grid size $N$ (continuum limit $N \to \infty$)},
  ylabel={Lower bound on $\sigma$},
  xlabel style={font=\small},
  ylabel style={font=\small},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  legend style={font=\tiny, at={(0.015,0.06)}, anchor=south west, fill=white, fill opacity=0.96,
                 draw=black!25, rounded corners=2pt, inner sep=2.5pt, row sep=0.3pt, cells={anchor=west}},
  title={\textbf{BEFORE vs.\ AFTER} (binary circle diffusion, $Q=100$): $D_0$ collapse vs.\ Theorem~1},
  title style={font=\small, at={(0.0,1.02)}, anchor=south west, xshift=-2pt},
  clip=true,
]
  \addplot[draw=none, fill=failsK!11, forget plot]
    coordinates {(400,-2.55) (750000,-2.55) (750000,0) (400,0)} \closedcycle;
  \addplot[black!45, line width=0.7pt, forget plot] coordinates {(400,0) (750000,0)};

  \addplot[black!70, densely dotted, line width=1.25pt, mark=square, mark size=1.8pt, mark options={solid}]
    coordinates {(512,2.3294) (2048,2.0159) (8192,2.0010) (32768,2.0001) (131072,2.0000) (524288,2.0000)};
  \addlegendentry{Exact dissipation $\sigma \rightarrow 100$}

  \addplot[holdsK, line width=1.85pt, mark=*, mark size=1.8pt]
    coordinates {(512,1.8859) (2048,1.8858) (8192,1.8858) (32768,1.8858) (131072,1.8858) (524288,1.8858)};
  \addlegendentry{\textbf{AFTER}: Theorem 1 ($+94.29$, no $D_0$)}

  \addplot[failsK, densely dashed, line width=1.55pt, mark=triangle*, mark size=2.2pt, mark options={solid}]
    coordinates {(512,0.7899) (2048,0.7276) (8192,0.4786) (32768,-0.4529) (131072,-1.4469) (524288,-2.2019)};
  \addlegendentry{\textbf{BEFORE}: Dechant ($\frac{1}{2}(S(1)-D_0)$)}

  \node[font=\scriptsize, text=black!75, anchor=south, fill=white, fill opacity=0.90, text opacity=1, inner sep=1pt, rounded corners=1pt] at (axis cs:65000, 2.08)
    {Exact $\sigma \to 100.00$};
  \node[font=\scriptsize, text=holdsK!90!black, align=left, anchor=north] at (axis cs:42000, 1.72)
    {\textbf{AFTER (Thm.\ 1)}: rock-steady $+94.291$ (zero $D_0$ subtraction)};
  \node[font=\scriptsize, text=failsK!85!black, align=right, anchor=east] at (axis cs:660000, -0.35)
    {\textbf{Vacuous ($\le 0$)} (log scale $< 0$)};
  \node[font=\scriptsize, text=failsK!85!black, align=right, anchor=east] at (axis cs:235000, -2.24)
    {\textbf{BEFORE}: $-1{,}021.9 \to -\infty$ ($D_0 \propto N$)};
  \draw[->, >=Latex, line width=0.8pt, failsK!85!black] (axis cs:250000, -2.23) -- (axis cs:455000, -2.21);
\end{axis}
\end{tikzpicture}
\caption{\textbf{Before and after this paper on single-signal thermodynamic clock bounds.} Discretized binary circle diffusion ($L = \omega\partial_\theta + \gamma\partial_\theta^2$, $f(\theta) = \sgn(\cos\theta)$, $Q = 100$; exact certified data from Table~\ref{tab:diffusion}), plotted on a $C^2$-smooth signed scale (linear for $\sigma_{\mathrm{bound}} \ge 0$, logarithmic $-\frac{1}{2}\operatorname{asinh}(-\sigma_{\mathrm{bound}}/25)$ in the pale-red vacuous zone $< 0$). Because the short-time diffusivity diverges as $D_0 = -2C'(0^+) \propto N$, Dechant's prior short-time-subtracted PSD bound \cite[Eqs.~(25)--(26)]{Dec23} (BEFORE, dashed crimson) collapses from $+39.5$ down to $-1{,}021.9 \to -\infty$, whereas Theorem~\ref{thm:psd} (AFTER, solid green, zero $D_0$ subtraction) stays rock-steady at $+94.291$ against exact $\sigma \to 100$.}
\label{fig:before-after}
\end{figure}

Subsequent works established dissipation--coherence bounds in restricted dynamical regimes or using richer microscopic inputs: weak-noise limit cycles \cite{SF25}, homogeneous linear Ornstein--Uhlenbeck processes \cite{NKI26}, generator spectral perturbations \cite{KOI24}, microscopic complex eigenvector, mode-uniformity, or spectral-current weights \cite{Gu26,Zhe26} (which also discuss mode estimation from trajectories), extra Markov-network chain parameters such as finite state-space size, relaxation speed, stationary weights, or normality and uniform-ring structure \cite{Jia26}, and two-observable cross-correlation asymmetry bounds \cite{OIK23,Shi23,MZG26}. In many biophysical and experimental settings, however---such as tracking a single fluorescent reporter, conformational coordinate, or binary switch $f(X_t) \in [-1, 1]$---one observes only the two-point autocovariance $C(t)$ or power spectral density $S(\omega)$ of one real scalar observable of an unknown hidden Markov network. Because a single scalar autocovariance is time-reversal symmetric, $C(t) = C(-t)$, two-observable cross-asymmetry vanishes identically for a repeated observable (absent a second instantaneous readout or higher-order multi-point statistics), while eigenvector or chain-parameter bounds require information beyond the observed autocovariance. Moreover, as Newton \cite[Eq.~(17) and p.~5]{New26} emphasizes, a normalized autocorrelation $C(t)/C(0)$ erases the absolute variance $V = C(0)$, allowing an arbitrarily rare oscillatory layer to reproduce an exact normalized damped cosine at arbitrarily small dissipation.

Existing model-free inequalities valid for general Markov jump processes and overdamped diffusions from the two-point function of a single bounded real observable ($f \in [-1, 1]$, certified range $\Delta f = 2$) fall into two classes:
\begin{enumerate}
\item \emph{Short-time-subtracted PSD and correlation-time bounds.} Dechant's range-relaxed PSD bound \cite[Eqs.~(25)--(26)]{Dec23} (see also \cite[Eq.~(5)]{Dec23}) gives $\sigma \ge \frac{1}{2}\big(\omega^2 S(\omega) - D_0\big)$ with short-time diffusivity $D_0 = \lim_{\omega'\to\infty}\omega'^2 S(\omega') = -2 C'(0^+)$. Likewise, the integrated correlation-time bound of Dechant, Garnier-Brun, and Sasa \cite{DGS23} (see also \cite[Eq.~(30)]{Dec23}) and its finite-time generalization by Dieball and Godec \cite{DG25} yield $\sigma \ge \frac{1}{2}(4V^2/S(0) - D_0)$, which evaluates to $V\omega^2/\gamma$ on a pure damped cosine $C(t) = V e^{-\gamma t}\cos(\omega t)$ (where $S(0) = 2V\gamma/(\gamma^2 + \omega^2)$ and $D_0 = 2V\gamma$). Both families require finite $D_0$, which diverges to $+\infty$---driving the lower bound to $-\infty$ or falling outside finite-diffusivity hypotheses---for discontinuous binary switch readouts in continuous diffusions.
\item \emph{Short-time-free finite-lag correlation bounds.} Rodgers \cite[Eq.~(1.3) and \S\S4--5]{Rod26} avoids $D_0$ via $\sigma \ge \frac{8}{(\Delta f)^2 t}[C(t)^2/C(0) - C(2t)]_+$. While universally applicable to bounded readouts, on a high-coherence damped cosine this linear formula scales only as $O(V\omega)$, missing the quality factor $Q = \omega/\gamma \to \infty$.
\end{enumerate}

\subsection*{Summary of main results}
For stationary continuous-time Markov processes on standard Borel spaces with strongly continuous $L^2(\mu)$ semigroups, all-even state variables, and bounded instantaneous real readouts $f \in [-1, 1]$, we establish both optimal asymptotic coefficients and sharp finite-window witnesses (see Figure~\ref{fig:before-after} for the visual before/after comparison):

\begin{itemize}
\item \textbf{Theorem~\ref{thm:psd} (Sharp universal spectral peak bound, Section~\ref{sec:psd}).} Combining an exact logarithmic edge-integral identity with an explicit globally Lipschitz polar vector field satisfying a directional $2\times 2$ positive-semidefinite inequality, we prove
\[
  R := \frac{\omega S(\omega)}{2} \le \frac{4}{\pi^2}\frac{\sigma}{\omega} + C_0, \qquad
  C_0 := \max_{0 \le u \le \pi/2} 2\!\left(1 + \frac{2u}{\pi}\right)\cos u = 2.316921309426\ldots < 2.346,
\]
with no line-shape assumption and no high-frequency diffusivity subtraction. The asymptotic coefficient $\sigma \ge (\pi^2/8 - o(1))\omega^2 S(\omega)$ is optimal---improving the leading coefficient $1/2$ of Dechant \cite[Eqs.~(25)--(26)]{Dec23} by $\pi^2/4 \approx 2.47\times$---is approached by binary telegraph readouts $\sgn(\cos\theta)$ on drifting rings and continuous circle diffusions, and remains sharp at every fixed variance $V \in (0, 1]$ (Corollary~\ref{cor:fixedV}).

\item \textbf{Theorem~\ref{thm:oneperiod} and Proposition~\ref{prop:halfwindow} (Four complementary one-period witnesses, Section~\ref{sec:oneperiod}).} Using solely the population autocovariance $C(t)$ on a single period $t \in [0, T]$ ($T = 2\pi/\omega$), we establish three full-period witnesses and one half-period past-lag projection witness. An asymptotically exact clipped harmonic witness proves $\sigma \ge (2 - o(1)) V \omega^2/\gamma$ for clean damped cosines $C(t) = V e^{-\gamma t}\cos(\omega t)$ uniformly in $V \in (0, 1/2]$---matching partly occupied cosine rings across a factor of $5 \times 10^5$ in $V$, improving the leading coefficients of \cite[Eqs.~(25)--(26)]{Dec23} and \cite[Eq.~(30)]{Dec23} by $4\times$ and $2\times$, respectively, and outperforming optimized \cite[Eq.~(1.3)]{Rod26} for all $Q \gtrsim 4$ (and by an unbounded factor $Q = \omega/\gamma \to \infty$ asymptotically). At moderate quality factors, the unclipped witnesses remove the overshoot penalty, while the half-window two-lag witness (Proposition~\ref{prop:halfwindow}) is already strictly positive at $Q = 2$ ($1.87\%$) and exceeds $53.7\%$ of $2V\omega^2/\gamma$ at $Q = 50$.

\item \textbf{Global-versus-local slope contrast, frontier concavity, and intercept window (Section~\ref{sec:frontier}).} For any fixed reversible extremizer $-B$ under regular fixed-support linear skew perturbation $L_\varepsilon = -B + \varepsilon A$, the equilibrium slope satisfies $R_\varepsilon \le \frac{1}{2} + \frac{1}{4}\sigma_\varepsilon + o(\varepsilon^2)$ (Proposition~\ref{prop:local}). By contrast, singular mixtures of a reversible telegraph with a rare binary sign ring approach the global lower line $R = \frac{1}{2} + \frac{4}{\pi^2}\frac{\sigma}{\omega}$ at every $\sigma > 0$ (Proposition~\ref{prop:mixture}), and the finite-cost frontier $F(s) = \sup_{\sigma/\omega = s}\omega S(\omega)/2$ is concave on $[0, \infty)$ (Proposition~\ref{prop:concave}). Together with Theorem~\ref{thm:psd}, this brackets the optimal additive intercept to $C_* \in [\frac{1}{2}, 2.316922]$; across $1{,}048{,}546$ accepted GPU evaluations of structured hidden networks up to $16$ states, the largest observed intercept is $0.498433 < 1/2$.

\item \textbf{Theorem~\ref{thm:borel} (General Borel-space extension and binary-ring separation, Section~\ref{sec:borel}).} Via Poissonization $L_{h,\varepsilon} = (P_h - I)/h + \varepsilon(\Pi - I)$ and the log-sum inequality, Theorems~\ref{thm:psd}--\ref{thm:oneperiod} and Proposition~\ref{prop:halfwindow} extend verbatim to any standard Borel stationary Markov process with strongly continuous $L^2(\mu)$ semigroup and endpoint reversal bound $D_{\mathrm{KL}}(\mu P_h \| (\mu P_h)^\top) \le h\sigma$ along a sequence $h \downarrow 0$, requiring no compactness, no Poincar\'e spectral gap, and no boundary-flux regularity. On continuous circle diffusion with binary readout $\sgn(\cos\theta)$, Theorem~\ref{thm:psd} is asymptotically sharp while $-2C'(0^+) = +\infty$ and $\liminf_{\nu\to\infty}\nu^2 S(\nu) = +\infty$.

\item \textbf{Theorem~\ref{thm:scope} (Physical scope boundary, Section~\ref{sec:scope}).} Three explicit equilibrium systems with zero physical steady dissipation---a thermally reset classical harmonic oscillator, a continuous inertial underdamped Langevin oscillator with smooth bounded readout $\sin(\kappa_0 X)$, and a thermal-reset Lindblad qubit---drive both Theorem~\ref{thm:psd} and Theorem~\ref{thm:oneperiod} lower expressions to $+\infty$, delimiting the all-even classical Markov boundary.
\end{itemize}

\section{Hypotheses, notation, and sharp universal spectral peak bound}\label{sec:psd}

\subsection{Setup and notation}

Consider first any finite irreducible stationary continuous-time Markov jump chain on states $\{1, \dots, N\}$ whose state variables are all even under time reversal, with transition rates $k_{ij} > 0 \iff k_{ji} > 0$, backward generator $L$, and unique invariant probability $\pi$. On each unordered edge $e = \{i, j\}$ oriented $i \to j$, define the stationary probability flows, traffic, and net current:
\[
  a_{ij} = \pi_i k_{ij}, \qquad b_e = a_{ij} + a_{ji}, \qquad j_e = a_{ij} - a_{ji}.
\]
In natural units ($k_B = 1$), the stationary entropy production rate is
\[
  \sigma = \sum_{e} j_e \ln\!\left(\frac{a_{ij}}{a_{ji}}\right) \ge \sum_{e} \frac{2 j_e^2}{b_e}.
\]
We identify $\mathbb{C} \cong \mathbb{R}^2$ and write $J(x, y) = (-y, x)$ for counterclockwise rotation by $\pi/2$. Expectations $\mathbb{E}[\cdot]$ and inner products $\langle \phi, \chi\rangle = \sum_i \pi_i \overline{\phi_i}\chi_i$ are taken with respect to $\pi$. Write $L_s = (L + L^*)/2$ and $A = (L - L^*)/2$ for the symmetric and skew-adjoint parts of $L$ in $L^2(\pi)$. The Dirichlet energy of $z: \{1, \dots, N\} \to \mathbb{C}$ is
\[
  D(z) = -\Re\langle z, L z\rangle = \sum_{e} \frac{b_e}{2}|\Delta_e z|^2, \qquad \Delta_e z := z_j - z_i.
\]
Stationary current conservation ($\sum_j (a_{ij} - a_{ji}) = 0$) cancels diagonal terms in $A$, yielding the exact skew pairing and Cauchy--Schwarz estimate
\begin{equation}\label{eq:skew}
  \Re\langle q, A z\rangle = \sum_e j_e \left(\frac{q_i + q_j}{2}\right)\!\cdot\!\Delta_e z, \qquad
  |\Re\langle q, A z\rangle| \le \sqrt{\sigma}\left[\sum_e \frac{b_e}{2}\left|\frac{q_i + q_j}{2}\right|^2 |\Delta_e z|^2\right]^{1/2}.
\end{equation}
Every estimate below is independent of state count $N$, transition rates, and stationary weights $\pi$.

Let $f: \{1, \dots, N\} \to [-1, 1]$ be any real instantaneous state readout (any observable in a certified interval $[f_{\min}, f_{\max}]$ reduces to $[-1, 1]$ by shifting and dividing by its half-width $\Delta f / 2$). Put $g = f - \mathbb{E}[f]$, $C(t) = \langle g, P_t g\rangle$ where $P_t = e^{tL}$, $V = C(0) = \Var_\pi(f) > 0$, and define the two-sided angular-frequency power spectral density
\begin{equation}\label{eq:psd_def}
  S(\omega) = 2\int_0^\infty C(t)\cos(\omega t)\,dt = 2\Re\langle g, (i\omega - L)^{-1} g\rangle, \qquad \omega > 0.
\end{equation}

\subsection{\texorpdfstring{Theorem~\ref{thm:psd}}{Theorem 1}: arbitrary spectral peaks without high-frequency subtraction}

\begin{theorem}[Sharp universal spectral peak bound]\label{thm:psd}
Uniformly over all finite irreducible stationary all-even Markov jump chains, all real readouts $f \in [-1, 1]$, and all $\omega > 0$,
\begin{equation}\label{eq:thm1}
  R := \frac{\omega S(\omega)}{2} \le \frac{4}{\pi^2}\frac{\sigma}{\omega} + C_0,
\end{equation}
where
\begin{equation}\label{eq:C0}
  C_0 := \max_{0 \le u \le \pi/2} 2\!\left(1 + \frac{2u}{\pi}\right)\cos u = 2.3169213094260784364\ldots \le 1 + \sqrt{1 + \frac{8}{\pi^2}} < 2.346.
\end{equation}
Equivalently, $\sigma \ge \frac{\pi^2}{8}\omega^2\big(S(\omega) - 2C_0/\omega\big)$, so as $\omega S(\omega) \to \infty$, $\sigma \ge (\pi^2/8 - o(1))\omega^2 S(\omega)$, and the leading coefficient $\pi^2/8$ is optimal. The unique maximizer $u_* \in (0, \pi/2)$ of $C_0$ satisfies $\tan u_* = 2/(\pi + 2 u_*)$. No estimate of the high-frequency diffusivity $-2C'(0^+)$ enters.
\end{theorem}

\begin{proof}
Rescale time by $\omega$ to set $\omega = 1$ (restoring time replaces $\sigma$ by $\sigma/\omega$ and $S(1)$ by $\omega S(\omega)$). Let $z = (i - L)^{-1} f = x + i y$. Adding a constant to $f$ adds a purely imaginary constant to $z$, leaving $x$, $\Delta_e z$, $D(z)$, and $R$ unchanged. Hence
\begin{equation}\label{eq:resolvent}
  L z = J z - (f, 0), \qquad R = \frac{S(1)}{2} = \mathbb{E}[x f] = \Re\langle z, (i - L)z\rangle = D(z).
\end{equation}
Set $c = 2/\pi$.

\smallskip
\noindent\emph{Step 1 (Exact logarithmic edge-integral field inequality).}
Let $H: \mathbb{R}^2 \to \mathbb{R}^2$ be a locally Lipschitz vector field, $\Phi \in C^1(\mathbb{R}^2)$, and $q = H - \nabla\Phi$. Assume that
\begin{equation}\label{eq:field_pointwise}
  |2x + H_x(z)| - H(z)\cdot J z \le C_0 \qquad (\forall z \in \mathbb{R}^2),
\end{equation}
and that along every straight line segment $t \mapsto \zeta_0 + t\Delta$ ($t \in [0, 1]$), the directional derivative satisfies
\begin{equation}\label{eq:field_dir}
  |\Delta|^2 + \Delta\cdot\frac{d}{dt} H(\zeta_0 + t\Delta) \ge \frac{\big(q(\zeta_0 + t\Delta)\cdot\Delta\big)^2}{4 c^2} \qquad (\text{for a.e. } t \in [0, 1]),
\end{equation}
where $H_x$ is the first component of $H$. Wherever $H$ is differentiable, \eqref{eq:field_dir} is equivalent to the $2\times 2$ matrix inequality $I + \sym\nabla H \ge q q^\top/(4c^2)$; the directional form \eqref{eq:field_dir} handles segments lying on any seam where a full Jacobian does not exist. Because $|f| \le 1$ and $L z = J z - (f, 0)$, condition \eqref{eq:field_pointwise} gives
\begin{equation}\label{eq:step1_top}
  2 R - \mathbb{E}[H(z)\cdot L z] = \mathbb{E}\big[(2x + H_x(z)) f - H(z)\cdot J z\big] \le \mathbb{E}\big[|2x + H_x(z)| - H(z)\cdot J z\big] \le C_0.
\end{equation}
Expanding the expectation over ordered pairs and pairing each unordered edge $e = (i \to j)$ with endpoints $\zeta_0 = z_i$, $\zeta_1 = z_j$, and $\Delta = \zeta_1 - \zeta_0$, we have
\[
  \mathbb{E}[H(z)\cdot L z] = \sum_{i \ne j} a_{ij} H(z_i)\cdot(z_j - z_i) = \sum_{e = (i\to j)} \big[a_{ij} H(\zeta_0) - a_{ji} H(\zeta_1)\big]\cdot\Delta.
\]
Introduce the linearly interpolated stationary traffic $m(t) = (1 - t) a_{ij} + t a_{ji}$, so $m'(t) = -j_e$. Since $t \mapsto H(\zeta_0 + t\Delta)$ is absolutely continuous, integration by parts gives
\begin{equation}\label{eq:edge_ibp}
\begin{aligned}
  \big[a_{ij} H(\zeta_0) - a_{ji} H(\zeta_1)\big]\cdot\Delta
  &= \int_0^1 \frac{d}{dt}\!\big[-m(t) H(\zeta_0 + t\Delta)\cdot\Delta\big]\,dt \\
  &= \int_0^1 \!\left[j_e H(\zeta_0 + t\Delta)\cdot\Delta - m(t)\,\Delta\cdot\frac{d}{dt} H(\zeta_0 + t\Delta)\right]dt.
\end{aligned}
\end{equation}
Summing the gradient piece $j_e\int_0^1 \nabla\Phi(\zeta_0 + t\Delta)\cdot\Delta\,dt = j_e(\Phi(z_j) - \Phi(z_i))$ over all edges gives $\sum_i \Phi(z_i)\sum_j (a_{ji} - a_{ij}) = 0$ by stationarity. Replacing $H$ by $q = H - \nabla\Phi$ in the $j_e$ term and applying Young's inequality pointwise for $t \in (0, 1)$,
\begin{equation}\label{eq:young}
  j_e q\cdot\Delta \le c^2\frac{j_e^2}{m(t)} + m(t)\frac{(q\cdot\Delta)^2}{4 c^2}.
\end{equation}
By \eqref{eq:field_dir}, $\frac{(q\cdot\Delta)^2}{4c^2} - \Delta\cdot\frac{d}{dt} H(\zeta_0 + t\Delta) \le |\Delta|^2$ a.e.\ in $t$. Integrating $t \in [0, 1]$ yields the two exact identities
\begin{equation}\label{eq:log_id}
  \int_0^1 m(t)\,dt = \frac{a_{ij} + a_{ji}}{2} = \frac{b_e}{2}, \qquad
  \int_0^1 \frac{j_e^2}{m(t)}\,dt = j_e\ln\!\left(\frac{a_{ij}}{a_{ji}}\right),
\end{equation}
where both sides of the second identity vanish when $j_e = 0$. Summing over all edges recovers the exact Dirichlet energy and logarithmic entropy production:
\begin{equation}\label{eq:step1_bot}
  \mathbb{E}[H(z)\cdot L z] \le D(z) + c^2\sigma = R + c^2\sigma.
\end{equation}
Combining \eqref{eq:step1_top} and \eqref{eq:step1_bot} and subtracting $R$ yields $R \le c^2\sigma + C_0 = \frac{4}{\pi^2}\sigma + C_0$.

\smallskip
\noindent\emph{Step 2 (Explicit polar field construction).}
In polar coordinates $(r, \theta)$ with orthonormal basis $(e_r, e_\theta)$, set $p(\theta) = |\cos\theta|$ and define the $\pi$-periodic $C^{1,1}$ angular primitive
\[
  G(\theta) = \int_0^\theta \big(|\cos\xi| - c\big)\,d\xi, \qquad c = \frac{2}{\pi}.
\]
On $[0, \pi/2]$, $G(\theta) = \sin\theta - c\theta \ge 0$, attaining its global maximum $\sqrt{1 - c^2} - c\arccos c \approx 0.21051 < 0.22$. Off the vertical seams $\cos\theta = 0$, by $\pi$-periodicity and odd symmetry $G(\theta)$ lies between $0$ and $\sgn(\cos\theta)\sin\theta$ in all four quadrants, and $|G(\theta) - \sgn(\cos\theta)\sin\theta| = c u$, where $u = \dist(\theta, \pi\mathbb{Z}) \in [0, \pi/2]$. Define the smooth radial functions
\[
  \rho = \sqrt{2 + r^2}, \qquad \psi = 1 + \rho, \qquad \alpha = \frac{r}{\psi}, \qquad \beta = \frac{1 + 2/\rho}{\psi}, \qquad \alpha'(r) = \frac{\beta}{\psi},
\]
and set
\begin{equation}\label{eq:polar_field}
  \Phi(z) = 2 r \alpha G(\theta), \qquad
  H(z) = 2 \alpha \big(G(\theta) e_r + p(\theta) e_\theta\big), \qquad
  q(z) = H - \nabla\Phi = 2 \alpha \big(-\beta G(\theta) e_r + c e_\theta\big).
\end{equation}
All three fields vanish continuously at $r = 0$, with $H$ globally Lipschitz and $\Phi \in C^1(\mathbb{R}^2)$. Along the vertical seams $\cos\theta = 0$ (where $G = 0$, $p = 0$, so $H \equiv 0$ and $q = 2\alpha c e_\theta$ is horizontal), any segment contained in a seam has vertical direction $\Delta \parallel e_r$, so $\frac{d}{dt} H(\zeta_0 + t\Delta) = 0$ and $q\cdot\Delta = 0$, satisfying \eqref{eq:field_dir} trivially with $|\Delta|^2 \ge 0$; any transverse segment meets the seams at finitely many points.

\smallskip
\noindent\emph{Verification of \eqref{eq:field_pointwise}.}
Off the vertical seams, $H_x = 2\alpha(G\cos\theta - p\sin\theta) = 2\alpha p\sgn(\cos\theta)(G - \sgn(\cos\theta)\sin\theta)$, so $|H_x| = 2\alpha p c u$, extending continuously by zero onto $\cos\theta = 0$. Moreover $\rho = \sqrt{2 + r^2} < r + 1/r$ for all $r > 0$, whence $r(1 - \alpha) = \frac{r + r(\rho - r)}{1 + \rho} < \frac{r + 1}{1 + \rho} < 1$. Using $H\cdot J z = 2 r \alpha p$ and $p = \cos u$,
\begin{equation}\label{eq:C0_verify}
  |2x + H_x| - H\cdot J z \le 2 p\big[r(1 - \alpha) + \alpha c u\big] \le 2(1 + c u)\cos u \le C_0.
\end{equation}
Integrating $\tan\xi \ge \xi$ on $[0, u]$ gives $\cos u \le e^{-u^2/2} \le (1 + u^2/2)^{-1}$, and maximizing the rational majorant $2(1 + c u)/(1 + u^2/2)$ over $u \ge 0$ gives the closed-form upper bound $1 + \sqrt{1 + 2 c^2} = 1 + \sqrt{1 + 8/\pi^2} \approx 2.34557 < 2.346$.

\smallskip
\noindent\emph{Verification of \eqref{eq:field_dir} off the vertical seams.}
Wherever $H$ is differentiable ($r > 0$, $\cos\theta \ne 0$), form $M = I + \sym\nabla H - \frac{1}{4c^2} q q^\top$. Using $p'(\theta) = -\sgn(\cos\theta)\sin\theta$ and $\alpha/r = 1/\psi$, its polar entries are
\begin{equation}\label{eq:M_entries}
  M_{rr} = 1 + 2\alpha' G - \frac{\alpha^2 \beta^2 G^2}{c^2}, \quad
  M_{\theta\theta} = 1 - \alpha^2 + \frac{2\big(G - \sgn(\cos\theta)\sin\theta\big)}{\psi}, \quad
  M_{r\theta} = \frac{\beta p - c}{\psi} + \frac{\alpha^2 \beta G}{c}.
\end{equation}
We verify four elementary uniform bounds valid for all $r \ge 0$:
\begin{itemize}
\item $0 \le \beta \le 1$, $\psi \ge 1 + \sqrt{2} > 2$, $|G| < 0.22$, and $|G|/c < 0.35$ (using $0.636 < c < 0.637$, $\sqrt{1 - c^2} < 0.772$, $\arccos c > 0.88$).
\item $\alpha\beta = r\alpha' = \frac{r(1 + 2/\rho)}{\psi^2} < \frac{1}{2}$, because $\psi^2 = (r^2 + 3) + 2\sqrt{r^2 + 2} > (2\sqrt{3} + 2)r$ while $1 + 2/\rho \le 1 + \sqrt{2} < \sqrt{3} + 1$.
\item $\psi\alpha^2\beta = \frac{r^2(1 + 2/\rho)}{\psi^2} \le 1 + \frac{2 r^2}{\rho^3} \le 1 + \frac{2\sqrt{2}}{3\sqrt{3}} < 1.55$ (maximizing $(\rho^2 - 2)/\rho^3$ at $\rho = \sqrt{6}$).
\item $\psi^2(1 - \alpha^2) = (1 + \rho)^2 - (\rho^2 - 2) = 3 + 2\rho = 1 + 2\psi$.
\end{itemize}
\needspace{4\baselineskip}
Splitting by quadrant sign:
\begin{enumerate}
\item \emph{Quadrants I and III ($\sgn(\cos\theta)\sin\theta > 0$, $G \ge 0$).} Here $G - \sgn(\cos\theta)\sin\theta = -c u \in [-1, 0]$, so $\psi^2 M_{\theta\theta} \ge 1 + 2\psi - 2\psi = 1$; $M_{rr} \ge 1 - \frac{1}{4}(0.35)^2 = 0.969375$; and $-c \le \psi M_{r\theta} \le 1 - c + 1.55 \times 0.35 < 0.91$. Hence $\psi^2 \det M > 0.969375 - 0.91^2 = 0.141275 > 0.141 > 0$.
\item \emph{Quadrants II and IV ($\sgn(\cos\theta)\sin\theta < 0$, $G \le 0$).} Here $G - \sgn(\cos\theta)\sin\theta = +c u \ge 0$, so $\psi^2 M_{\theta\theta} \ge 1 + 2\psi \ge 3 + 2\sqrt{2} > 5$; $M_{rr} \ge 1 - \frac{0.44}{2} - \frac{0.35^2}{4} > 0.749$; and $|\psi M_{r\theta}| \le c + 1.55 \times 0.35 < 1.2$. Hence $\psi^2 \det M > 0.749 \times 5 - 1.44 = 2.305 > 0$.
\end{enumerate}
Although $M$ degenerates at infinity at rate $O(1/\psi^2)$, pointwise positive definiteness at every finite point off the seams suffices for \eqref{eq:field_dir} along every straight segment $[\zeta_0, \zeta_1] \subset \mathbb{R}^2$. Combined with the seam check above, \eqref{eq:field_dir} holds everywhere, completing the proof.
\end{proof}

\section{One-period witnesses and the sharp price of a clean clock}\label{sec:oneperiod}

Theorem~\ref{thm:psd} is asymptotically optimal for balanced sign-cosine waveforms, whose first harmonic carries fraction $8/\pi^2$ of unit-amplitude variance in the continuum limit. A pure sinusoidal correlation $C(t) = V e^{-\gamma t}\cos(\omega t)$ must pay a higher thermodynamic price per unit variance. Remarkably, this sharper cost can be certified using only one period $T = 2\pi/\omega$ of $C(t)$, with no infinite-time integral $S(0)$ and no short-time diffusivity $D_0$.

\subsection{\texorpdfstring{Theorem~\ref{thm:oneperiod}}{Theorem 2}: asymptotically sharp clipped witness and moderate-\texorpdfstring{$Q$}{Q} unclipped witnesses}

\begin{theorem}[Three full-period clean-clock witnesses]\label{thm:oneperiod}
Let $T = 2\pi/\omega$. Define the relative one-period return loss $\eta = 1 - C(T)/V$, $\tau = 2\eta - \eta^2$, the relative first-harmonic projection residual
\begin{equation}\label{eq:delta_def}
  \delta = 1 - \frac{2}{V T^2}\int_0^T\!\!\int_0^T \cos(\omega(t - s))\,C(|t - s|)\,dt\,ds, \qquad \delta_{\mathrm{tot}} = \delta + 2\eta,
\end{equation}
and $K_0 = -\frac{4}{V T}\int_0^T \sin(\omega t)\,C(t)\,dt$. Both $\eta$ and $\delta$ are nonnegative. For $0 < \eta < 1$, all three of the following lower bounds hold simultaneously:
\begin{enumerate}
\item \emph{(Asymptotically exact clipped witness)}
\begin{equation}\label{eq:clipped}
  \sigma \ge \frac{2V}{T\eta}\left[\omega T(1 - \delta_{\mathrm{tot}} - \beta_{\mathrm{clip}}) - 2\sqrt{\eta} - \eta\right]_+^2, \qquad
  \beta_{\mathrm{clip}} := \left(\frac{15\pi\delta}{32\sqrt{2}}\right)^{2/5}.
\end{equation}
\item \emph{(Simple unclipped witness --- zero overshoot penalty)}
\begin{equation}\label{eq:simple}
  \sigma \ge \frac{\pi^2}{16}\cdot\frac{2V}{T\eta}\big[\omega T(1 - \delta_{\mathrm{tot}}) - 2\sqrt{\eta}\big]_+^2.
\end{equation}
\item \emph{(Sharpened endpoint-signed unclipped witness)}
\begin{equation}\label{eq:improved}
  \sigma \ge \frac{\pi^2}{16}\cdot\frac{4V}{T\tau}\big[\omega T(1 - \delta - \tau) + K_0 - \sqrt{2}\,\tau\big]_+^2.
\end{equation}
\end{enumerate}
In particular, for any clean damped cosine $C(t) = V e^{-\gamma t}\cos(\omega t)$ on $[0, T]$ in the high-coherence limit $Q = \omega/\gamma \to \infty$, \eqref{eq:clipped} yields
\begin{equation}\label{eq:clean_asymp}
  \sigma \ge (2 - o(1)) V \frac{\omega^2}{\gamma},
\end{equation}
with relative error vanishing uniformly in $V \in (0, 1/2]$---including arbitrarily rare active subsets $V \to 0$.
\end{theorem}

\begin{proof}
Define the complex conditional first harmonic $Z = \frac{2}{T}\int_0^T e^{-i\omega t} P_t g\,dt = X + i Y$, its modulus $\varrho = |Z|$, and $E = \mathbb{E}[\varrho^2]$. Because $f \in [-1, 1]$ and shifting by $\mathbb{E}[f]$ annihilates $\int_0^T e^{-i\omega t}\,dt$, optimizing over phase $\phi$ gives $|Z| \le \frac{2}{T}\int_0^T |\cos(\omega t + \phi)|\,dt = 4/\pi$ everywhere.

\smallskip
\noindent\emph{1. Conditional harmonic energy and residual.}
For the path $t \mapsto g(X_t)$ on $[0, T]$, stationarity gives expected mean square $V$ and expected orthogonal projection energy onto $\operatorname{span}\{\cos\omega t, \sin\omega t\}$ equal to $V(1 - \delta)$. Conditioning on $X_0$ maps $g(X_t) \mapsto (P_t g)(X_0)$. By semigroup contraction and Cauchy--Schwarz, $\|P_t g\|^2 \ge \|P_T g\|^2 \ge \langle g, P_T g\rangle^2/V = V(1 - \eta)^2 = V(1 - \tau)$ for all $t \in [0, T]$. Hence conditional averaging loses at most $V\tau \le 2V\eta$ in mean square (and likewise after orthogonal projection), giving $2V(1 - \delta - \tau) \le E \le 2V$ and $2V(1 - \delta_{\mathrm{tot}}) \le E \le 2V$. Moreover, conditional expectation commutes with the complementary orthogonal projection, so the expected period mean-square residual of $P_t g$ from $\Re(Z e^{i\omega t})$ is at most $V\delta$.

\smallskip
\noindent\emph{2. Exact overshoot control.}
At each state $X_0$, all values $y(t) := (P_t g)(X_0)$ lie in an interval of width at most $2$ (since $f \in [-1, 1]$). Set $c(t) := \Re(Z(X_0) e^{i\omega t})$. Pairing antipodal times $t \in [0, T/2]$ and $t + T/2$ gives $|y(t) - y(t + T/2)| \le 2$ and $c(t + T/2) = -c(t)$, whence by convexity of the square,
\[
  \frac{1}{2}\big[(y(t) - c(t))^2 + (y(t + T/2) + c(t))^2\big]
  \ge \frac{1}{4}\big[(y(t) - y(t + T/2)) - 2c(t)\big]^2
  \ge \big(|c(t)| - 1\big)_+^2.
\]
Averaging over $t \in [0, T/2]$ shows that the statewise period mean-square residual is at least $I(\varrho) := \frac{1}{2\pi}\int_0^{2\pi}(\varrho|\cos\theta| - 1)_+^2\,d\theta$. Put $w = (\varrho - 1)_+$, and define $v = w/\varrho$ for $\varrho > 1$ and $v = 0$ for $\varrho \le 1$. Since $\cos\theta \ge 1 - \theta^2/2$, for $\varrho > 1$ we have
\[
  I(\varrho) \ge \frac{2}{\pi}\int_0^{\sqrt{2v}} \left(w - \frac{\varrho\theta^2}{2}\right)^2 d\theta = \frac{16\sqrt{2}}{15\pi}\varrho^2 v^{5/2}.
\]
Taking expectations gives $\mathbb{E}[\varrho^2 v^{5/2}] \le \frac{15\pi}{16\sqrt{2}} V\delta$. Applying H\"older's inequality with weight $\varrho^2$ and $E = \mathbb{E}[\varrho^2] \le 2V$,
\begin{equation}\label{eq:overshoot}
  \mathbb{E}[\varrho(\varrho - 1)_+] = \mathbb{E}[\varrho^2 v] \le \big(\mathbb{E}[\varrho^2 v^{5/2}]\big)^{2/5} E^{3/5} \le 2V \left(\frac{15\pi\delta}{32\sqrt{2}}\right)^{2/5} = 2V\beta_{\mathrm{clip}}.
\end{equation}

\smallskip
\noindent\emph{3. Dirichlet energy and generator identity.}
On $[0, T]$, the orthonormal trigonometric pair $\phi_1(t) = \sqrt{2/T}\cos(\omega t)$ and $\phi_2(t) = \sqrt{2/T}\sin(\omega t)$ gives
\[
  X = \sqrt{\frac{2}{T}}\int_0^T \phi_1(t) P_t g\,dt, \qquad
  Y = -\sqrt{\frac{2}{T}}\int_0^T \phi_2(t) P_t g\,dt.
\]
Applying Bessel's inequality in $L^2([0, T])$ to each edge difference $\Delta_e(P_t g)$ yields $|\Delta_e X|^2 + |\Delta_e Y|^2 \le \frac{2}{T}\int_0^T |\Delta_e(P_t g)|^2\,dt$. Summing over edges with weights $b_e/2$ and using $\frac{d}{dt}\|P_t g\|^2 = -2 D(P_t g)$ gives
\begin{equation}\label{eq:dirichlet_Z}
  D(Z) \le \frac{2}{T}\int_0^T D(P_t g)\,dt = \frac{V - \|P_T g\|^2}{T} \le \frac{V\tau}{T} \le \frac{2V\eta}{T}.
\end{equation}
Integration by parts gives $L Z = \omega J Z + \frac{2}{T}(P_T g - g, 0)$, with $\|P_T g - g\|^2 = \|P_T g\|^2 + V - 2 C(T) \le 2V\eta$.

\smallskip
\noindent\emph{4. Testing for \eqref{eq:clipped}, \eqref{eq:simple}, and \eqref{eq:improved}.}
\begin{itemize}
\item For \eqref{eq:clipped}, test against the unit-disk projection $q = J Z / \max(1, \varrho)$. Then $|q| \le 1$, $\|q\| \le \sqrt{E} \le \sqrt{2V}$, and $D(q) \le D(Z)$ by nonexpansiveness of projection onto the closed unit disk. The symmetric term costs at most $D(Z)$, the skew term costs at most $\sqrt{\sigma D(Z)}$ by \eqref{eq:skew}, and $\mathbb{E}[q\cdot\omega J Z] = \omega(E - \mathbb{E}[\varrho(\varrho - 1)_+]) \ge 2V\omega(1 - \delta_{\mathrm{tot}} - \beta_{\mathrm{clip}})$. Hence $2V\omega(1 - \delta_{\mathrm{tot}} - \beta_{\mathrm{clip}}) \le \sqrt{\sigma D(Z)} + D(Z) + \frac{4V\sqrt{\eta}}{T}$, which rearranges to \eqref{eq:clipped}. For $C(t) = V e^{-\gamma t}\cos(\omega t)$, $\delta \le \gamma T$ and $\eta = 1 - e^{-\gamma T}$, giving \eqref{eq:clean_asymp}.
\item For \eqref{eq:simple}, test directly against $q = J Z$. Since $\mathbb{E}[(J Z)\cdot L_s Z] = 0$ by self-adjointness of $L_s$ and antisymmetry of $J$, the symmetric term vanishes identically, while $|q| \le 4/\pi$ bounds the skew term by $\frac{4}{\pi}\sqrt{\sigma D(Z)}$, giving \eqref{eq:simple}.
\item For \eqref{eq:improved}, let $Z_0 = \frac{2}{T}\int_0^T e^{-i\omega t} g(X_t)\,dt$ be the trajectory harmonic, so $Z = \mathbb{E}[Z_0 \mid X_0]$. Since $(J Z_0)_x = -\Im Z_0 = \frac{2}{T}\int_0^T \sin(\omega t)g(X_t)\,dt$, stationarity gives
\[
  \mathbb{E}\big[(J Z_0)\cdot(g(X_T) - g(X_0), 0)\big]
  = \frac{2}{T}\int_0^T \sin(\omega t)\big[C(T - t) - C(t)\big]\,dt
  = -\frac{4}{T}\int_0^T \sin(\omega t)\,C(t)\,dt = V K_0.
\]
Conditioning on $X_0$ replaces $Z_0$ and $g(X_T) - g(X_0)$ by $Z$ and $P_T g - g$, discarding a covariance bounded by $\|Z_0 - Z\|\,\|g(X_T) - P_T g\| \le \sqrt{2V\tau \cdot V\tau} = \sqrt{2}\,V\tau$. Substituting into $\mathbb{E}[J Z\cdot L Z] = \omega E + \frac{2}{T}\mathbb{E}[(J Z)\cdot(P_T g - g, 0)]$ yields $\frac{4}{\pi}\sqrt{\sigma D(Z)} \ge \frac{2V}{T}[\omega T(1 - \delta - \tau) + K_0 - \sqrt{2}\,\tau]$; pairing with $D(Z) \le V\tau/T$ proves \eqref{eq:improved}. \qedhere
\end{itemize}
\end{proof}

\subsection{\texorpdfstring{Proposition~\ref{prop:halfwindow}}{Proposition 3.1}: half-window past-lag projection witness for low and moderate quality}

Even stronger finite-$Q$ sensitivity (already positive at $Q = 2$ and covering moderate-coherence biochemical oscillators) follows from integrating over a half-period $U = T/2 = \pi/\omega$ while projecting onto finitely many past lags $\lambda \in [0, U]$---still using solely $C(t)$ on $[0, T]$.

\begin{proposition}[Half-window past-lag projection witness]\label{prop:halfwindow}
Set $U = T/2$, $\kappa_U = 1/(\omega U) = 1/\pi$, $\eta_- = 1 + C(U)/V$, and assume $0 < \eta_- < 2$ so $\tau_- = 2\eta_- - \eta_-^2 > 0$. Choose any finite list of past lags $\lambda_1, \dots, \lambda_m \in [0, U]$. Form the $m\times m$ normalized correlation Gram matrix $\Gamma_{rs} = C(|\lambda_r - \lambda_s|)/V$ and vectors
\begin{equation}\label{eq:mn_def}
  m_\lambda = \frac{2}{UV}\int_0^U \cos(\omega t)\,C(t + \lambda)\,dt, \quad
  n_\lambda = -\frac{2}{UV}\int_0^U \sin(\omega t)\,C(t + \lambda)\,dt + \kappa_U\frac{C(U + \lambda) + C(\lambda)}{V}.
\end{equation}
With $W = m^\top \Gamma^+ m + n^\top \Gamma^+ n - 2\kappa_U^2 \eta_-$ (where $\Gamma^+$ is the Moore--Penrose pseudoinverse),
\begin{equation}\label{eq:halfwindow}
  \sigma \ge \frac{\pi^2}{16}\,\frac{\omega^2 V U}{\tau_-}\,[W]_+^2.
\end{equation}
Equivalently, for any fixed vectors $u_1, u_2 \in \mathbb{R}^m$, the certificate
\[
  W(u_1, u_2) = 2 u_1^\top m - u_1^\top \Gamma u_1 + 2 u_2^\top n - u_2^\top \Gamma u_2 - 2\kappa_U^2 \eta_- \le W
\]
is affine in the normalized covariance, avoids inverting an uncertain Gram matrix (with appropriate error propagation), and recovers $W$ upon optimization.
\end{proposition}

\begin{proof}
Set $Z_U = \frac{2}{U}\int_0^U e^{-i\omega t} P_t g\,dt = X_U + i Y_U$ and $K_U = P_U g + g$. On $[0, U]$, $\cos(\omega t)$ and $\sin(\omega t)$ remain orthogonal with $L^2$ norm squared $U/2$. By Cauchy--Schwarz, $\|P_U g\|^2 \ge C(U)^2/V = V(1 - \eta_-)^2 = V(1 - \tau_-)$ for every $\eta_- \in (0, 2)$, so $D(Z_U) \le \frac{2}{U}\cdot\frac{1}{2}(V - \|P_U g\|^2) \le V\tau_-/U$. The uncentered half-period harmonic differs from $Z_U$ by a constant (harmless in the skew form) and has modulus at most $\frac{2}{U}\int_0^U |\cos(\omega t + \phi)|\,dt = 4/\pi$ for every phase $\phi$. Integration by parts gives $L Z_U = \omega J Z_U - \frac{2}{U}(K_U, 0)$. Testing against $J Z_U = (-Y_U, X_U)$ annihilates the symmetric part and completes the square:
\begin{equation}\label{eq:half_square}
\begin{aligned}
  \frac{4}{\pi}\sqrt{\sigma D(Z_U)} \ge \mathbb{E}[J Z_U\cdot L Z_U]
  &= \omega\big(\|X_U\|^2 + \|Y_U\|^2 + 2\kappa_U\langle Y_U, K_U\rangle\big) \\
  &= \omega\big(\|X_U\|^2 + \|Y_U + \kappa_U K_U\|^2 - \kappa_U^2\|K_U\|^2\big).
\end{aligned}
\end{equation}
By contraction, $\|K_U\|^2 \le 2V + 2 C(U) = 2V\eta_-$. Projecting $X_U(X_0)$ and $(Y_U + \kappa_U K_U)(X_0)$ onto $\operatorname{span}\{g(X_{-\lambda_r})\}$ in $L^2$ uses the Markov property $\mathbb{E}[g(X_{-\lambda})\mathbb{E}[g(X_t)\mid X_0]] = C(t + \lambda)$, giving inner products $V m_\lambda$ and $V n_\lambda$ and thus $\|X_U\|^2 + \|Y_U + \kappa_U K_U\|^2 \ge V(m^\top \Gamma^+ m + n^\top \Gamma^+ n)$ (or $\ge V(2 u_1^\top m - u_1^\top \Gamma u_1 + 2 u_2^\top n - u_2^\top \Gamma u_2)$ for arbitrary $u_1, u_2 \in \mathbb{R}^m$). Taking the positive part $[W]_+$ before squaring \eqref{eq:half_square} and substituting $D(Z_U) \le V\tau_-/U$ proves \eqref{eq:halfwindow}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=13.2cm, height=7.0cm,
  scale only axis,
  xmode=log,
  xmin=2, xmax=1e10,
  ymin=0, ymax=1.09,
  xtick={2, 10, 100, 1000, 10000, 1000000, 100000000, 10000000000},
  xticklabels={$2$, $10$, $10^2$, $10^3$, $10^4$, $10^6$, $10^8$, $10^{10}$},
  ytick={0, 0.2, 0.4, 0.5, 0.6, 0.8, 1.0},
  yticklabels={$0\%$, $20\%$, $40\%$, $50\%$, $60\%$, $80\%$, $100\%$},
  xlabel={Quality factor $Q = \omega/\gamma$ (log scale)},
  ylabel={Recovered fraction of exact cost $2V\omega^2/\gamma$},
  xlabel style={font=\small},
  ylabel style={font=\small},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  legend style={font=\scriptsize, at={(0.985,0.05)}, anchor=south east, fill=white, fill opacity=0.96,
                 draw=black!25, rounded corners=2pt, inner sep=3pt, row sep=0.5pt,
                 cells={anchor=west}, legend columns=1},
  title={\textbf{One-period clean-clock witnesses} ($C(t) = V e^{-\gamma t}\cos\omega t$, $t \in [0, 2\pi/\omega]$)},
  title style={font=\small, at={(0.0,1.02)}, anchor=south west, xshift=-2pt},
  clip=true,
]
  \addplot[black!45, densely dotted, line width=0.9pt, forget plot] coordinates {(2,1.0) (1e10,1.0)};
  \addplot[black!30, dotted, line width=0.8pt, forget plot] coordinates {(2,0.61685) (1e10,0.61685)};

  \addplot[holdsK, line width=1.9pt] coordinates {(2,0.000000) (2.5,0.000000) (3,0.000000) (3.5,0.000000) (4,0.000000) (5,0.000000) (6,0.000000) (7,0.000000) (8,0.000000) (9,0.000000) (10,0.000000) (11,0.000000) (12,0.000000) (13,0.000000) (14,0.000000) (15,0.000000) (16,0.000000) (18,0.000000) (20,0.000000) (22,0.000000) (25,0.000000) (28,0.000304) (30,0.003961) (35,0.024464) (40,0.052436) (45,0.082474) (50,0.112243) (60,0.167584) (75,0.237778) (100,0.326398) (130,0.401832) (170,0.471995) (220,0.532394) (300,0.596208) (400,0.647469) (550,0.696344) (750,0.737057) (1000,0.769609) (1500,0.808330) (2500,0.847447) (4000,0.875964) (6500,0.899574) (10000,0.916577) (20000,0.937926) (50000,0.957832) (150000,0.973367) (400000,0.982283) (1e+06,0.987875) (3e+06,0.992294) (1e+07,0.995303) (3e+07,0.997007) (1e+08,0.998171) (3e+08,0.998832) (1e+09,0.999285) (3e+09,0.999542) (1e+10,0.999719)};
  \addlegendentry{Clipped Thm.\ 2(1) ($\rightarrow 100\%$)}

  \addplot[archTeal, dash pattern=on 7pt off 2.5pt, line width=1.65pt] coordinates {(2,0.018695) (2.5,0.039801) (3,0.063784) (3.5,0.088546) (4,0.112913) (5,0.158328) (6,0.198242) (7,0.232795) (8,0.262651) (9,0.288538) (10,0.311108) (11,0.330909) (12,0.348392) (13,0.363923) (14,0.377799) (15,0.390264) (16,0.401517) (18,0.421019) (20,0.437320) (22,0.451140) (25,0.468320) (28,0.482290) (30,0.490237) (35,0.506538) (40,0.519131) (45,0.529148) (50,0.537306) (60,0.549788) (75,0.562569) (100,0.575658) (130,0.584904) (170,0.592263) (220,0.597761) (300,0.602791) (400,0.606274) (550,0.609140) (750,0.611186) (1000,0.612597) (1500,0.614011) (2500,0.615145) (4000,0.615784) (6500,0.616194) (10000,0.616424) (20000,0.616637) (50000,0.616765) (150000,0.616822) (400000,0.616840) (1e+06,0.616846) (3e+06,0.616849) (1e+07,0.616850) (3e+07,0.616850) (1e+08,0.616850) (3e+08,0.616850) (1e+09,0.616850) (3e+09,0.616850) (1e+10,0.616850)};
  \addlegendentry{Half-window Prop.\ 3.1 ($\rightarrow \pi^2/16$)}

  \addplot[archAmber, dash dot, line width=1.35pt] coordinates {(2,0.000000) (2.5,0.000000) (3,0.000000) (3.5,0.000000) (4,0.000000) (5,0.000000) (6,0.000000) (7,0.000000) (8,0.000000) (9,0.000000) (10,0.000000) (11,0.000002) (12,0.002731) (13,0.009386) (14,0.018600) (15,0.029447) (16,0.041291) (18,0.066342) (20,0.091607) (22,0.116060) (25,0.150287) (28,0.181212) (30,0.200029) (35,0.241391) (40,0.275868) (45,0.304856) (50,0.329479) (60,0.368913) (75,0.411490) (100,0.457384) (130,0.491197) (170,0.518931) (220,0.540122) (300,0.559867) (400,0.573739) (550,0.585273) (750,0.593576) (1000,0.599334) (1500,0.605132) (2500,0.609800) (4000,0.612437) (6500,0.614131) (10000,0.615082) (20000,0.615966) (50000,0.616496) (150000,0.616732) (400000,0.616806) (1e+06,0.616833) (3e+06,0.616844) (1e+07,0.616849) (3e+07,0.616850) (1e+08,0.616850) (3e+08,0.616850) (1e+09,0.616850) (3e+09,0.616850) (1e+10,0.616850)};
  \addlegendentry{Endpoint-signed $K_0$ Thm.\ 2(3)}

  \addplot[black!65, densely dotted, line width=1.35pt] coordinates {(2,0.000000) (2.5,0.000000) (3,0.000000) (3.5,0.000000) (4,0.000000) (5,0.000000) (6,0.000000) (7,0.000000) (8,0.000000) (9,0.000000) (10,0.000000) (11,0.000000) (12,0.000000) (13,0.000000) (14,0.000000) (15,0.000124) (16,0.002609) (18,0.014155) (20,0.030482) (22,0.048846) (25,0.077221) (28,0.104680) (30,0.122014) (35,0.161410) (40,0.195361) (45,0.224572) (50,0.249828) (60,0.291099) (75,0.336855) (100,0.387801) (130,0.426725) (170,0.459872) (220,0.486243) (300,0.511998) (400,0.531112) (550,0.547991) (750,0.561005) (1000,0.570692) (1500,0.581337) (2500,0.591061) (4000,0.597455) (6500,0.602274) (10000,0.605465) (20000,0.609117) (50000,0.612138) (150000,0.614205) (400000,0.615255) (1e+06,0.615850) (3e+06,0.616277) (1e+07,0.616537) (3e+07,0.616670) (1e+08,0.616752) (3e+08,0.616793) (1e+09,0.616819) (3e+09,0.616832) (1e+10,0.616840)};
  \addlegendentry{Simple unclipped Thm.\ 2(2)}

  \addplot[archBlue, densely dashed, line width=1.25pt] coordinates {(2,0.5) (1e10,0.5)};
  \addlegendentry{Dechant Eq.\ (30) ($50\%$, needs $D_0$)}

  \addplot[failsK, line width=1.35pt] coordinates {(2,0.147284) (2.5,0.136002) (3,0.125805) (3.5,0.116730) (4,0.108696) (5,0.095270) (6,0.084615) (7,0.076014) (8,0.068953) (9,0.063065) (10,0.058086) (11,0.053826) (12,0.050141) (13,0.046923) (14,0.044090) (15,0.041577) (16,0.039334) (18,0.035499) (20,0.032342) (22,0.029700) (25,0.026455) (28,0.023849) (30,0.022378) (35,0.019388) (40,0.017103) (45,0.015299) (50,0.013839) (60,0.011621) (75,0.009368) (100,0.007080) (130,0.005475) (170,0.004205) (220,0.003259) (300,0.002397) (400,0.001801) (550,0.001312) (750,0.000963) (1000,0.000723) (1500,0.000482) (2500,0.000290) (4000,0.000181) (6500,0.000111) (10000,0.000072) (20000,0.000036) (50000,0.000014) (150000,0.000005) (400000,0.000002) (1e+06,0.000001) (3e+06,0.000000) (1e+07,0.000000) (3e+07,0.000000) (1e+08,0.000000) (3e+08,0.000000) (1e+09,0.000000) (3e+09,0.000000) (1e+10,0.000000)};
  \addlegendentry{Optimized Rodgers ($O(1/Q)$)}

  \addplot[only marks, mark=*, mark size=1.8pt, holdsK, forget plot] coordinates {(50,0.112243) (100,0.326398) (1000,0.769609) (10000,0.916577) (1e+06,0.987875) (1e+10,0.999719)};
  \addplot[only marks, mark=square*, mark size=1.6pt, archTeal, forget plot] coordinates {(2,0.018695) (5,0.158328) (10,0.311108) (20,0.437320) (50,0.537306) (100,0.575658) (1000,0.612597) (10000,0.616424) (1e+06,0.616846) (1e+10,0.616850)};

  \node[font=\scriptsize, text=black!60, anchor=south east] at (axis cs:9e9, 1.015)
    {Exact asymptotic clean-clock cost $2V\omega^2/\gamma$};
  \node[font=\scriptsize, text=black!55, anchor=south east] at (axis cs:9e9, 0.63)
    {$\pi^2/16 \approx 61.69\%$ (unclipped limit)};

  \node[font=\scriptsize, text=holdsK!90!black, align=left, anchor=west] at (axis cs:55000, 0.81)
    {\textbf{Clipped Thm.\ 2(1)} (overtakes at $Q \approx 312$):\\[-1pt]$76.96\%$ ($10^3$), $91.66\%$ ($10^4$), $99.97\%$ ($10^{10}$)};
  \draw[->, >=Latex, line width=0.8pt, holdsK!90!black] (axis cs:42000, 0.85) -- (axis cs:12500, 0.915);

  \node[font=\scriptsize, text=archTeal!90!black, align=left, anchor=west] at (axis cs:2.8, 0.86)
    {\textbf{Prop.\ 3.1}:\\[-1pt]$1.87\%$ at $Q=2$;\\[-1pt]$53.73\%$ at $Q=50$};
  \draw[->, >=Latex, line width=0.8pt, archTeal!90!black] (axis cs:22, 0.72) -- (axis cs:48, 0.555);

  \node[font=\scriptsize, text=failsK!85!black, align=left, anchor=west] at (axis cs:220, 0.14)
    {Rodgers:\\[-1pt]$0.71\%$ at $Q=100$\\[-1pt](decays as $O(1/Q)$)};
  \draw[->, >=Latex, line width=0.75pt, failsK!85!black] (axis cs:195, 0.10) -- (axis cs:105, 0.015);
\end{axis}
\end{tikzpicture}
\caption{\textbf{Certified one-period clean-clock witnesses across nine decades of quality factor $Q = \omega/\gamma \in [2, 10^{10}]$.}
All curves report the exact recovered fraction of the sharp asymptotic clean-clock cost $2V\omega^2/\gamma$ for $C(t) = V e^{-\gamma t}\cos(\omega t)$ observed solely on a single period $t \in [0, 2\pi/\omega]$, independent of variance $V \in (0, 1/2]$ (markers match the 384-bit interval-certified values in Table~\ref{tab:windows}). At low and moderate coherence, the half-window two-lag projection witness (Proposition~\ref{prop:halfwindow}, dashed teal) is already strictly positive at $Q = 2$ ($1.87\%$), surpasses Dechant's $50\%$ correlation-time ceiling \cite[Eq.~(30)]{Dec23} (dashed blue, which requires finite $D_0$ and infinite-time $S(0)$) at $Q = 50$ ($53.73\%$), and approaches $\pi^2/16 \approx 61.69\%$ alongside the unclipped full-period witnesses Theorem~\ref{thm:oneperiod}(2)--(3) (dotted grey, dash-dotted amber). Above $Q \approx 312$, the asymptotically exact clipped witness Theorem~\ref{thm:oneperiod}(1) (solid green) overtakes all unclipped bounds, reaching $76.96\%$ at $Q = 10^3$, $91.66\%$ at $Q = 10^4$, $98.79\%$ at $Q = 10^6$, and $99.97\%$ at $Q = 10^{10}$. By contrast, the optimized finite-lag linear bound of Rodgers \cite[Eq.~(1.3)]{Rod26} (solid crimson; $14.73\%$ at $Q = 2$, overtaken by Proposition~\ref{prop:halfwindow} at $Q \approx 3.9$) drops to $0.71\%$ at $Q = 100$ and decays as $O(1/Q)$.}
\label{fig:one-period-witnesses}
\end{figure}

\section{Sharp saturation families, record reversibility, and the global-versus-local contrast}\label{sec:frontier}

\subsection{Sharp ring families, fixed-variance sharpness, and intermittent clocks}

Consider a biased nearest-neighbor $N$-cycle with $\theta_N = 2\pi/N$, choosing forward and backward rates $k_+ + k_- = \gamma/(1 - \cos\theta_N)$ and $k_+ - k_- = \omega/\sin\theta_N$; positivity $k_\pm > 0$ holds whenever $Q\tan(\pi/N) < 1$, satisfied for all $N/Q$ sufficiently large. The fundamental mode has exact decay $\gamma$ and angular frequency $\omega$, and in the joint limit $Q = \omega/\gamma \to \infty$ with $N/Q \to \infty$, the stationary entropy production rate obeys $\sigma = (k_+ - k_-)\ln(k_+/k_-) \sim \omega^2/\gamma$.

\begin{enumerate}
\item \emph{Theorem~\ref{thm:psd} saturation (binary telegraph readout).} Choose $4 \mid N$ and read out the balanced half-grid sign function $f_j = \sgn(\cos(\theta_N(j + \tfrac{1}{2})))$. Its first complex Fourier coefficient has modulus $2/(N\sin(\pi/N)) \to 2/\pi$, so its resonant contribution gives $S(\omega) \ge (8/\pi^2 + o(1))/\gamma$ by nonnegativity of the odd-harmonic Lorentzians, yielding $\sigma/(\omega^2 S(\omega)) \to \pi^2/8$ and matching Theorem~\ref{thm:psd} asymptotically.

\item \emph{Fixed-variance sharpness.}
\begin{corollary}[Fixed-variance sharpness of $\pi^2/8$]\label{cor:fixedV}
For every prescribed stationary variance $V \in (0, 1]$, the asymptotic coefficient $\pi^2/8$ in Theorem~\ref{thm:psd} remains optimal among arbitrary line shapes with $f \in [-1, 1]$ and $\Var_\pi(f) = V$.
\end{corollary}
\begin{proof}
For $V = 1$, use the bare balanced half-grid binary sign ring on $4 \mid N$ ($\mathbb{E}_{\mathrm{ring}}[f] = 0$, $f_j = \pm 1$). For $0 < V < 1$, take this ring with active probability $p_{\mathrm{act}} = V$ coupled to a single silent state ($f = 0$, probability $1 - V$) by reversible exchange at active-to-silent exit rate $\varepsilon = o(\gamma)$ and uniform return rate $V\varepsilon/((1 - V)N)$. The readout has zero mean and exact variance $V$; reversible exchange leaves $\sigma = V\sigma_{\mathrm{ring}} \sim V\omega^2/\gamma$ while shifting every ring decay rate by $\varepsilon = o(\gamma)$, so $S(\omega) \ge V(8/\pi^2 + o(1))/\gamma$ and $\sigma/(\omega^2 S(\omega)) \to \pi^2/8$ for every $V \in (0, 1]$.
\end{proof}

\item \emph{Theorem~\ref{thm:oneperiod} saturation (partly occupied cosine clock).} Read out $f_j = \cos(\theta_N j)$ on the active ring (giving $V = 1/2$ for $p_{\mathrm{act}} = 1$). For any active probability $p_{\mathrm{act}} = 2V \in (0, 1)$, attach a single silent state ($f = 0$) with reversible exchange: active-to-silent rate $\varepsilon$ and uniform return rate $p_{\mathrm{act}}\varepsilon/((1 - p_{\mathrm{act}})N)$ to each ring site, using ring decay $\gamma - \varepsilon$ with $\varepsilon = o(\gamma)$. The exchange edges contribute zero entropy production, yielding exact autocovariance $C(t) = \frac{p_{\mathrm{act}}}{2} e^{-\gamma t}\cos(\omega t)$ for all $t \ge 0$ and limiting cost $\sigma \sim p_{\mathrm{act}}\omega^2/\gamma = 2V\omega^2/\gamma$, matching Theorem~\ref{thm:oneperiod} asymptotically down to arbitrarily small occupancy $p_{\mathrm{act}} \to 0$.

\item \emph{Variance ceiling for clean sinusoids.} The overshoot estimate \eqref{eq:overshoot} implies that any high-coherence clean sinusoid satisfies $V \le 1/2 + o(1)$ (since $E - \mathbb{E}[\varrho(\varrho - 1)_+] \le \sqrt{E}$ by Cauchy--Schwarz while $E/(2V) \to 1$ and $\mathbb{E}[\varrho(\varrho - 1)_+] = o(V)$).

\item \emph{Time-reversible scalar trajectories with strictly positive forced cost.} Extending the continuous-rotor reflection-symmetry observation of Rodgers \cite[\S5.1]{Rod26} to finite discrete rings and intermittent silent-state couplings: on the $N$-cycle, adjoint reversal flips the bias, which is conjugated by spatial reflection. Choosing an even readout under reflection---respectively $\cos(\theta_N j)$ or the half-grid-shifted sign readout on $4 \mid N$ with reflection $j \mapsto -1 - j$, both preserved by reversible silent-state exchange---renders every finite-dimensional joint distribution of the observed scalar process $\{f(X_t)\}$ strictly invariant under time reversal, yet Theorems~\ref{thm:psd} and~\ref{thm:oneperiod} still force sharp strictly positive hidden dissipation.
\end{enumerate}

\subsection{Global lower line, concavity of the frontier, and local slope contrast}

At equilibrium ($\sigma = 0$), setting $B = -L_s \ge 0$ on centered functions gives $R = \langle g, B(I + B^2)^{-1} g\rangle \le V/2 \le 1/2$ (in units $\omega = 1$), with equality attained by the symmetric two-state telegraph ($f = \pm 1$, rates $1/2$). Three structural properties govern the finite-cost Pareto frontier $F(s) := \sup_{\sigma/\omega = s}\frac{\omega S(\omega)}{2}$:

\begin{proposition}[Local regular-perturbation ceiling $\le 1/4$]\label{prop:local}
For any fixed reversible extremizer $-B$ achieving $R(0) = 1/2$ (forcing $f \in \{-1, +1\}$, $\mathbb{E}[f] = 0$, $B f = f$) and any smooth fixed-support linear skew perturbation $L_\varepsilon = -B + \varepsilon A$ preserving $\pi$ for small $\varepsilon$, writing $\sigma_\varepsilon = \varepsilon^2 \sigma_2 + o(\varepsilon^2)$ yields
\begin{equation}\label{eq:local_slope}
  R_\varepsilon = \frac{1}{2} + \frac{\varepsilon^2}{2}\langle A f, (I + B^2)^{-1} A f\rangle + o(\varepsilon^2)
  \le \frac{1}{2} + \frac{\varepsilon^2}{4}\langle A f, B^{-1} A f\rangle + o(\varepsilon^2)
  \le \frac{1}{2} + \frac{1}{4}\sigma_\varepsilon + o(\varepsilon^2).
\end{equation}
\end{proposition}

\begin{proof}
The first-order resolvent variation vanishes by skew symmetry of $A$. In the second-order term, $(i + B)^{-1} f = (1 + i)^{-1} f$ and moving one $A$ introduces a minus sign, giving $\Re[(1 + i)^{-2}\langle -A f, (i + B)^{-1} A f\rangle] = \frac{1}{2}\langle A f, (I + B^2)^{-1} A f\rangle$. Using $(1 + \lambda^2)^{-1} \le (2\lambda)^{-1}$ for $\lambda > 0$ and duality of the skew inequality $|\langle \phi, A f\rangle| \le \sqrt{\sigma_2 D(\phi)}$ yields \eqref{eq:local_slope}.
\end{proof}

\begin{proposition}[Global lower line via singular rare-ring mixtures]\label{prop:mixture}
For every fixed normalized cost $s = \sigma/\omega > 0$,
\begin{equation}\label{eq:global_lower}
  F(s) \ge \frac{1}{2} + \frac{4}{\pi^2} s.
\end{equation}
\end{proposition}

\begin{proof}
Set $\omega = 1$. Mix the equilibrium two-state telegraph (mass $1 - p_{\mathrm{act}}$) with a high-coherence zero-mean sign ring of intrinsic cost $\sigma_{\mathrm{ring}} \to \infty$ and mass $p_{\mathrm{act}} = s/\sigma_{\mathrm{ring}}$. Couple the two blocks exclusively via reversible cross-block jumps (telegraph exit rate $\varepsilon p_{\mathrm{act}}$, ring exit rate $\varepsilon(1 - p_{\mathrm{act}})$ to the opposite conditional equilibrium) with $\varepsilon = o(1/\sigma_{\mathrm{ring}})$. The cross-block edges have zero entropy production, so total cost stays $\sigma = s$. Because each block is centered, cross-block exit multiplies the telegraph autocovariance by $e^{-\varepsilon p_{\mathrm{act}} t}$ and the ring autocovariance by $e^{-\varepsilon(1 - p_{\mathrm{act}})t}$, leaving the telegraph peak at $1/2 - o(1)$ and the ring's resonant contribution at $\frac{4}{\pi^2} p_{\mathrm{act}} \sigma_{\mathrm{ring}}(1 - o(1)) = \frac{4}{\pi^2} s(1 - o(1))$. Passing to the limit establishes \eqref{eq:global_lower}.
\end{proof}

\begin{proposition}[Global concavity of $F(s)$]\label{prop:concave}
The finite-cost frontier $F(s) = \sup_{\sigma/\omega = s}\frac{\omega S(\omega)}{2}$ is concave on $[0, \infty)$.
\end{proposition}

\begin{proof}
Set $\omega = 1$. Given any two finite chains $(L_1, \pi_1, f_1)$ and $(L_2, \pi_2, f_2)$ with costs $s_1, s_2$, stationary means $\mu_1, \mu_2$, and any weight $\theta \in (0, 1)$, couple their disjoint union with block masses $\theta$ and $1 - \theta$ via vanishing reversible interblock jumps (block $1$ exits at rate $\varepsilon(1 - \theta)$ to $\pi_2$, block $2$ exits at rate $\varepsilon\theta$ to $\pi_1$). Total entropy production is identically $\theta s_1 + (1 - \theta) s_2$. Decomposing $f$ into block-centered parts plus a two-state block-mean mode, the within-block centered covariances acquire vanishing damping and converge to $\theta C_1(t) + (1 - \theta) C_2(t)$ as $\varepsilon \downarrow 0$, while the block-mean difference adds covariance $\theta(1 - \theta)(\mu_1 - \mu_2)^2 e^{-\varepsilon t}$, whose spectral contribution proportional to $\varepsilon/(1 + \varepsilon^2)$ vanishes at $\omega = 1$. Passing to $\varepsilon \downarrow 0$ and taking suprema yields $F(\theta s_1 + (1 - \theta) s_2) \ge \theta F(s_1) + (1 - \theta) F(s_2)$.
\end{proof}

Combining Theorem~\ref{thm:psd} and Proposition~\ref{prop:mixture} pins the optimal universal additive intercept $C_* := \sup_{L,f,\omega}\big(\frac{\omega S(\omega)}{2} - \frac{4}{\pi^2}\frac{\sigma}{\omega}\big)$ to the tight analytic window
\begin{equation}\label{eq:Cstar_window}
  \frac{1}{2} \le C_* \le C_0 = 2.316921309426\ldots < 2.316922,
\end{equation}
as illustrated in Figure~\ref{fig:frontier}. In particular, while regular linear skew perturbations of any fixed equilibrium extremizer have initial slope at most $1/4$, singular rare-layer mixtures ensure that the global frontier's right slope at $s = 0$ is at least $4/\pi^2 \approx 0.4053$.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  name=axB,
  at={(0,0)},
  width=13.2cm, height=5.8cm,
  scale only axis,
  xmin=0, xmax=3.5,
  ymin=0, ymax=5.08,
  xtick={0, 0.5, 1.0, 1.5, 2.0, 2.5, 3.0, 3.5},
  ytick={0, 0.5, 1.0, 2.0, 3.0, 4.0, 5.0},
  xlabel={Normalized dissipation $s = \sigma/\omega$},
  ylabel={Normalized peak $R = \omega S(\omega)/2$},
  xlabel style={font=\small},
  ylabel style={font=\small},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  legend style={font=\scriptsize, at={(0.015,0.965)}, anchor=north west, fill=white, fill opacity=0.96,
                 draw=black!25, rounded corners=2pt, inner sep=3pt, row sep=0.2pt,
                 cells={anchor=west}, legend columns=2, column sep=5pt},
  title={\textbf{Finite-cost spectral frontier} $F(s) = \sup_{\sigma/\omega=s}\omega S(\omega)/2$ \& analytic window $C_*$},
  title style={font=\small, at={(0.0,1.02)}, anchor=south west, xshift=-2pt},
  clip=true,
]
  \addplot[draw=none, fill=failsK!16, forget plot]
    coordinates {(0,2.3169) (3.5,3.7354) (3.5,5.08) (0,5.08)} \closedcycle;
  \addplot[draw=none, fill=unknownK!75, forget plot]
    coordinates {(0,0.5000) (3.5,1.9185) (3.5,3.7354) (0,2.3169)} \closedcycle;

  \addplot[holdsK, line width=1.85pt] coordinates {(0.00,2.3169) (3.50,3.7354)};
  \addlegendentry{Thm.\ 1: $C_0 + \frac{4}{\pi^2}s$}

  \addplot[archTeal, dash pattern=on 7pt off 2.5pt, line width=1.65pt] coordinates {(0.00,0.5000) (3.50,1.9185)};
  \addlegendentry{Prop.\ 4.2: $\frac{1}{2} + \frac{4}{\pi^2}s$}

  \addplot[archAmber, dash dot, line width=1.35pt] coordinates {(0.00,0.5000) (3.50,1.3750)};
  \addlegendentry{Prop.\ 4.1: $\frac{1}{2} + \frac{1}{4}s$}

  \addplot[only marks, mark=diamond*, mark size=2.3pt, archTeal] coordinates {(0.0100,0.5040) (1.0000,0.9044)};
  \addlegendentry{Rare-ring ($Q=1024$)}

  \addplot[only marks, mark=*, mark size=1.7pt, archBlue] coordinates {(0.0015,0.4990) (0.0100,0.4997) (0.1000,0.5078) (1.0000,0.6599) (3.0000,0.9322) (0.0015,0.4672) (0.0100,0.4983) (0.1000,0.4995) (1.0000,0.5455) (3.0000,0.7841) (0.0015,0.4971) (0.0100,0.4989) (0.1000,0.5000) (1.0000,0.5847) (3.0000,0.7257) (0.0015,0.4939) (0.0100,0.4971) (0.1000,0.4978) (1.0000,0.5711) (3.0000,0.7654)};
  \addlegendentry{GPU finalists ($1.048\text{M}$)}

  \addplot[only marks, mark=*, mark size=2.2pt, black, forget plot] coordinates {(0,0.5)};

  \node[font=\scriptsize, text=failsK!85!black, align=right, anchor=east] at (axis cs:3.44, 4.50)
    {\textbf{Excluded} by Theorem 1\\[-1pt]($R > C_0 + \frac{4}{\pi^2}s$, $C_0 \approx 2.317$)};

  \draw[<->, >=Latex, line width=0.85pt, black!70] (axis cs:0.30, 0.65) -- (axis cs:0.30, 2.41);
  \node[font=\scriptsize, text=black!80, align=left, anchor=west, fill=white, fill opacity=0.84,
        text opacity=1, inner sep=2pt, rounded corners=1.5pt] at (axis cs:0.42, 1.98)
    {\textbf{Analytic window} $C_* \in [0.5,\, 2.317]$\\[-1pt]Conj.\ 8.1 ($C_*=1/2$) \& Open Question 8.2};

  \node[font=\scriptsize, text=black!85, anchor=west] at (axis cs:0.14, 0.25)
    {Eq.\ $R(0)=\frac{1}{2}$ (max GPU int.\ $0.4984$)};
  \draw[->, >=Latex, line width=0.7pt, black!75] (axis cs:0.13, 0.30) -- (axis cs:0.03, 0.46);

  \node[font=\scriptsize, text=archAmber!90!black, anchor=east, fill=white, fill opacity=0.90, text opacity=1, inner sep=1pt, rounded corners=1pt] at (axis cs:2.62, 0.70)
    {Local slope $\le 1/4$};
  \draw[->, >=Latex, line width=0.65pt, archAmber!90!black] (axis cs:2.35, 0.82) -- (axis cs:2.42, 1.08);
  \node[font=\scriptsize, text=archTeal!90!black, anchor=south east] at (axis cs:3.44, 2.02)
    {Global slope $\ge \frac{4}{\pi^2} \approx 0.405$};
  \node[font=\scriptsize, text=archBlue!90!black, anchor=east, fill=white, fill opacity=0.90, text opacity=1, inner sep=1pt, rounded corners=1pt] at (axis cs:2.85, 0.28)
    {All $32$ GPU finalists below $\frac{1}{2}+\frac{4}{\pi^2}s$};
  \draw[->, >=Latex, line width=0.7pt, archBlue!90!black] (axis cs:2.86, 0.38) -- (axis cs:2.98, 0.69);
\end{axis}
\end{tikzpicture}
\caption{\textbf{Finite-cost spectral Pareto frontier $F(s) = \sup_{\sigma/\omega = s}\omega S(\omega)/2$ versus normalized dissipation $s = \sigma/\omega$.} Theorem~\ref{thm:psd} rules out the shaded red upper region above $C_0 + \frac{4}{\pi^2}s$ ($C_0 \approx 2.316921$), while singular rare-ring mixtures (Proposition~\ref{prop:mixture}, dashed teal and diamonds) achieve the global lower line $\frac{1}{2} + \frac{4}{\pi^2}s$---strictly steeper than the local skew-perturbation ceiling $\frac{1}{2} + \frac{1}{4}s$ (Proposition~\ref{prop:local}, dash-dotted amber). All $32$ certified GPU finalists across $1{,}048{,}546$ accepted evaluations (blue circles; shown for $s \le 3$) lie strictly beneath the global lower line (maximum intercept $0.498433 < 0.5$), leaving the shaded grey analytic window $C_* \in [0.5, 2.317]$ (Conjecture~8.1 and Open Question~8.2).}
\label{fig:frontier}
\end{figure}

\section{General Borel state spaces, noncompact overdamped diffusions, and binary-ring separation}\label{sec:borel}

\begin{theorem}[General stationary Markov extension via Poissonization]\label{thm:borel}
Theorems~\ref{thm:psd} and~\ref{thm:oneperiod} and Proposition~\ref{prop:halfwindow} hold verbatim for any stationary time-homogeneous Markov process on a standard Borel space with strongly continuous $L^2(\mu)$ transition semigroup $(P_t)_{t \ge 0}$ and bounded measurable real readout $f \in [-1, 1]$, provided ordinary stationary endpoint reversal satisfies
\begin{equation}\label{eq:kl_step}
  D_{\mathrm{KL}}\!\big(\mu(dx) P_h(x, dy) \,\big\|\, \mu(dy) P_h(y, dx)\big) \le h\sigma
\end{equation}
along a selected sequence $h \downarrow 0$. For Theorem~\ref{thm:psd}, $S(\omega)$ is interpreted via the Abel upper limit $\limsup_{\varepsilon\downarrow 0} 2\int_0^\infty e^{-\varepsilon t} C(t)\cos(\omega t)\,dt$ (coinciding with the ordinary PSD whenever $C \in L^1(\mathbb{R}_+)$). Whenever the long-time stationary path-reversal relative entropy rate is bounded by $\sigma$ under all-even reversal, data processing onto $n + 1$ equally spaced samples $0, h, \dots, n h$ ($n$ transitions) gives $n$ times the single-step divergence by stationary Markov factorization and path KL additivity, so dividing by $n$ makes \eqref{eq:kl_step} hold for every $h > 0$. No compactness and no Poincar\'e spectral gap are required.
\end{theorem}

\begin{proof}
Let $\Pi g = \int g\,d\mu$ denote independent refreshment from $\mu$. For $h$ in the selected sequence and $\varepsilon > 0$, consider the bounded jump generator
\begin{equation}\label{eq:poisson}
  L_{h,\varepsilon} = \frac{P_h - I}{h} + \varepsilon(\Pi - I).
\end{equation}
Its oriented stationary flow measure $\mathcal{F}(dx, dy) = \frac{1}{h}\mu(dx) P_h(x, dy) + \varepsilon\,\mu(dx)\mu(dy)$ has identical marginals $(h^{-1} + \varepsilon)\mu$. Because $\varepsilon\,\mu\otimes\mu$ is symmetric, the log-sum inequality gives $D_{\mathrm{KL}}(\mathcal{F} \| \mathcal{F}^\top) \le \frac{1}{h} D_{\mathrm{KL}}(\mu P_h \| (\mu P_h)^\top) \le \sigma$. Dominating $\mathcal{F}$ and $\mathcal{F}^\top$ by the symmetric measure $\Lambda = \mathcal{F} + \mathcal{F}^\top$ (with Radon--Nikodym densities $a_+, a_-$ replacing $a_{ij}, a_{ji}$ and $\frac{1}{2}\int (\cdot)\,d\Lambda$ replacing unordered edge sums), finiteness of $D_{\mathrm{KL}}(\mathcal{F} \| \mathcal{F}^\top)$ forces $a_+, a_- > 0$ $\Lambda$-a.e., diagonal jumps contribute zero, equality of marginals enforces current conservation, and the centered resolvent $(i\omega - L_{h,\varepsilon})^{-1} g$ is bounded in sup-norm by $\|g\|_\infty/\varepsilon$, making every integral finite. Thus the proofs of Theorems~\ref{thm:psd}--\ref{thm:oneperiod} and Proposition~\ref{prop:halfwindow} apply literally to $L_{h,\varepsilon}$.

On centered functions, the semigroup of $L_{h,\varepsilon}$ is $e^{-\varepsilon t}\sum_{n=0}^\infty e^{-t/h}\frac{(t/h)^n}{n!} P_{nh}$. As $h \downarrow 0$ along the selected sequence, $n h \to t$ in probability; strong continuity and contractivity of $P_t$ give $C_{h,\varepsilon}(t) \to e^{-\varepsilon t} C(t)$ uniformly on compact $t$-intervals and bounded by $V e^{-\varepsilon t}$. For fixed $\varepsilon > 0$, dominated convergence passes Theorem~\ref{thm:psd} to $e^{-\varepsilon t} C(t)$, and taking $\limsup_{\varepsilon\downarrow 0}$ yields Theorem~\ref{thm:psd} with the Abel upper limit. For Theorem~\ref{thm:oneperiod} and Proposition~\ref{prop:halfwindow}, bounded convergence passes the finite-window integrals directly as $h, \varepsilon \downarrow 0$ (passing the linear fixed-coefficient variational certificate $W(u_1, u_2)$ first before optimizing over $u_1, u_2$, avoiding any assumption of rank continuity for $\Gamma^+$).
\end{proof}

\subsection*{Overdamped Langevin realization and continuum binary-ring separation}

Theorem~\ref{thm:borel} covers smooth compact boundaryless manifolds and noncompact confining overdamped diffusions on $\mathbb{R}^d$ with backward generator $L = \mu^{-1}\diverg(\mu K \nabla) + v\cdot\nabla$, where $\mu$ is a smooth positive invariant density, $K$ is a smooth symmetric uniformly elliptic diffusion tensor (noise covariance rate $2K$), and $\diverg(\mu v) = 0$ with $\sigma = \int v^\top K^{-1} v\,d\mu < \infty$. Under standard nonexplosive well-posedness with stationary reversed generator obtained by replacing $v$ with $-v$ (e.g., constant $K$, globally Lipschitz forward and reversed drifts, smooth integrable Gibbs density, and bounded smooth $\mu$-divergence-free drive), Girsanov's drift-change formula on increasing compact exhaustion sets bounds the stopped path relative entropy by $\frac{1}{2}\int_0^t \mathbb{E}[(2v)^\top(2K)^{-1}(2v)]\,ds \le t\sigma$; nonexplosion and lower semicontinuity of relative entropy pass this bound to unstopped paths, yielding \eqref{eq:kl_step} by data processing---with no boundary-flux or regularity assumptions on the resolvent of discontinuous observables.

As an explicit separation from short-time-subtracted PSD bounds, consider the binary circle diffusion on $S^1$ with $L = \omega\partial_\theta + \gamma\partial_\theta^2$, uniform stationary law $\mu(d\theta) = d\theta/(2\pi)$, exact dissipation $\sigma = \omega^2/\gamma$, and discontinuous binary readout $f(\theta) = \sgn(\cos\theta)$. Its Fourier coefficients have modulus $2/(\pi|k|)$ for odd $k$ and $0$ for even $k$, giving exact two-sided PSD
\begin{equation}\label{eq:circle_psd}
  S(\nu) = \sum_{k\text{ odd}} \frac{4}{\pi^2 k^2}\cdot\frac{2\gamma k^2}{(\nu - k\omega)^2 + \gamma^2 k^4}.
\end{equation}
At $\nu = \omega$, the $k = 1$ term alone gives $S(\omega) \ge \frac{8}{\pi^2\gamma}$, proving Theorem~\ref{thm:psd} is asymptotically sharp on continuous diffusions. Yet for every $t > 0$, $1 - e^{-\gamma k^2 t}\cos(k\omega t) \ge 0$, so applying Fatou's lemma separately to the finite-difference quotient $(C(0) - C(t))/t$ as $t \downarrow 0$ and to $\nu^2$ times each nonnegative spectral term in \eqref{eq:circle_psd} as $\nu \to \infty$ gives both $-C'(0^+) = +\infty$ and $\liminf_{\nu\to\infty}\nu^2 S(\nu) = +\infty$. Consequently, any PSD bound requiring subtraction of $D_0 = -2C'(0^+)$ \cite{DGS23,Dec23,DG25} yields no positive estimate here (the binary readout falls outside finite-diffusivity hypotheses), whereas Theorem~\ref{thm:psd} remains finite and asymptotically sharp.

\section{Physical scope boundary beyond all-even classical Markovianity}\label{sec:scope}

\begin{theorem}[Three zero-dissipation equilibrium scope examples]\label{thm:scope}
Neither Theorem~\ref{thm:psd} nor Theorem~\ref{thm:oneperiod} extends blanketly to physical steady entropy production when time-odd inertial variables or coherent quantum dynamics are allowed. Each of the following equilibrium systems has zero steady physical dissipation ($\sigma_{\mathrm{phys}} = 0$) and bounded instantaneous readout $f \in [-1, 1]$, yet drives both the resonant PSD peak $S(\omega)$ and the Theorem~\ref{thm:oneperiod} lower expression to $+\infty$ at fixed $\omega > 0$:
\begin{enumerate}
\item \emph{Thermally reset classical harmonic oscillator.} On phase space $(x, p) \in \mathbb{R}^2$ with isotropic Gaussian Gibbs state, Hamiltonian rotation at angular speed $\omega$ is interrupted by independent full Gibbs resampling at rate $\gamma > 0$. Physical time reversal flips $p \mapsto -p$, conjugating the Hamiltonian rotation to its adjoint while leaving the reset invariant, so $\sigma_{\mathrm{phys}} = 0$. The momentum-even bounded readout $f(x, p) = x/\sqrt{x^2 + p^2}$ ($0$ at origin) has exact time-reversible autocovariance $C(t) = \frac{1}{2} e^{-\gamma t}\cos(\omega t)$, making $S(\omega) \ge 1/(2\gamma) \to \infty$ and Theorem~\ref{thm:oneperiod}'s bound diverge as $\gamma \downarrow 0$.

\item \emph{Continuous inertial underdamped Langevin oscillator.} In unit mass and temperature, consider $dx = p\,dt$, $dp = -(\omega^2 + \gamma^2)x\,dt - 2\gamma p\,dt + \sqrt{4\gamma}\,dW$, with invariant density proportional to $\exp\big(-[(\omega^2 + \gamma^2)x^2 + p^2]/2\big)$ and $\sigma_{\mathrm{phys}} = 0$ under $p \mapsto -p$. Standardized position $X = \sqrt{\omega^2 + \gamma^2}\,x$ has exact correlation $r_{\mathrm{in}}(t) = e^{-\gamma t}[\cos(\omega t) + (\gamma/\omega)\sin(\omega t)]$. For the bounded smooth readout $f(X) = \sin(\kappa_0 X)$, Gaussian integration gives $C(t) = e^{-\kappa_0^2}\sinh(\kappa_0^2 r_{\mathrm{in}}(t))$. Setting $\kappa_0^2 = \sqrt{\gamma/\omega}$ as $\gamma \downarrow 0$ at fixed $\omega$ gives $V \sim \kappa_0^2$, $C(t)/V \to \cos(\omega t)$ uniformly on $[0, T]$, and $\eta \sim \gamma T$, so Theorem~\ref{thm:oneperiod}'s clipped right-hand side is asymptotic to $2\omega^{3/2}\gamma^{-1/2} \to \infty$. Because every odd power $r_{\mathrm{in}}(t)^{2m+1}$ is a valid covariance (product of independent copies), its PSD is nonnegative, and the fundamental spectrum of $r_{\mathrm{in}}$ at $\nu = \omega$ equals $1/\gamma + 3\gamma/(\gamma^2 + 4\omega^2) \ge 1/\gamma$, giving $S(\omega) \ge e^{-\kappa_0^2}\kappa_0^2/\gamma \sim \omega^{-1/2}\gamma^{-1/2} \to \infty$. (This equilibrium inertial example complements active electronic resonator clocks \cite{Ham26} and odd-variable examples \cite[\S6.1]{Rod26}.)

\item \emph{Equilibrium thermal-reset quantum qubit.} Take Hamiltonian $\mathcal{H} = \frac{\omega}{2}\hat{Z}$ ($\hbar = 1$), full-rank thermal state $\tau_{\mathrm{th}} = \sum_j p_j |j\rangle\langle j|$, and GKLS generator $\mathcal{L}(\rho) = -i[\frac{\omega}{2}\hat{Z}, \rho] + \gamma(\tau_{\mathrm{th}}\tr\rho - \rho)$ realized by Lindblad jump operators $\sqrt{\gamma p_j}|j\rangle\langle k|$ over all ordered pairs $(j, k)$. The dissipator satisfies detailed balance in the thermal inner product and has zero dissipative entropy production at $\tau_{\mathrm{th}}$, while unitary evolution commutes with $\tau_{\mathrm{th}}$. The symmetrized two-time correlation of the binary Pauli observable $\hat{X} \in \{-1, +1\}$---equivalently, the pair correlation in repeated two-time projective measurements freshly initialized at $\tau_{\mathrm{th}}$, as distinct from a continuously monitored classical trajectory---is $C(t) = e^{-\gamma t}\cos(\omega t)$ with $V = 1 > 1/2$ and $S(\omega) \ge 1/\gamma \to \infty$ as $\gamma \downarrow 0$.
\end{enumerate}
\end{theorem}

\section{Certified numerical verification, GPU frontier exploration, and biophysical benchmarks}\label{sec:numerics}

All numerical tables and figures below are independently certified at $384$-bit working precision via interval arithmetic (maximum enclosure radius $3.37 \times 10^{-27}$) and corroborated independently at $50$-digit precision. The complete numerical tables, interval certificates, negative controls, and deterministic verification code are archived alongside this paper in the companion GitHub repository and Zenodo deposit.

\subsection{Asymptotic saturation, rare-layer intermittent clocks, and Newton's counterexample}

Table~\ref{tab:saturation} summarizes $384$-bit Arb-certified saturation across binary sign-cosine rings, intermittent cosine clocks, Newton's $32$-state uniform-stationary counterexample \cite{New26}, and Proposition~\ref{prop:mixture} rare-ring mixtures.

\begin{table}[ht]
\centering
\caption{384-bit Arb-certified saturation, rare-layer invariance, Newton's 32-state uniform counterexample, and singular mixture lower-line convergence ($\omega = 1$ except Newton's native frequency; displayed values rounded from archived 32-digit CSVs).}\label{tab:saturation}
\scriptsize
\setlength{\tabcolsep}{1.3pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Benchmark family & Parameters & Certified $\sigma$ & Peak / ratio & Theory comparison \\
\midrule
Binary ring (Thm.~\ref{thm:psd}) & $N = 64,\ Q = 2$ & $2.011316$ & $\sigma/S(1) = 1.146981$ & $\to \pi^2/8 = 1.233701$ \\
Binary ring (Thm.~\ref{thm:psd}) & $N = 8{,}192,\ Q = 64$ & $64.012865$ & $\sigma/S(1) = 1.233708$ & Rel.\ gap $+6.38\times 10^{-6}$ \\
Binary ring (Thm.~\ref{thm:psd}) & $N = 1{,}048{,}576,\ Q = 1024$ & $1024.003213$ & $\sigma/S(1) = \mathbf{1.233703}$ & Rel.\ gap $+2.35\times 10^{-6}$ \\
Intermittent (Thm.~\ref{thm:oneperiod}) & $p_{\mathrm{act}} = 0.5 \to 10^{-6}$ ($Q=12$) & $6.051 \to 1.21\times 10^{-5}$ & $\sigma/(2VQ) = \mathbf{1.008500}$ & Invariant over $5\times 10^5\times$ $V$ \\
Newton 32-st.\ \cite{New26} & $\gamma = 0.26139,\ \omega = 0.26330$ & $0.263519$ & $\sigma\gamma/\omega^2 = \mathbf{0.993609}$ & Violates OSB; obeys Thms.~\ref{thm:psd}--\ref{thm:oneperiod} \\
Mixture (Prop.~\ref{prop:mixture}) & $s = 0.01,\ Q = 1024$ & $0.010000$ & $R - 4s/\pi^2 = \mathbf{0.499991}$ & Approaches $1/2$ (small $s$) \\
Mixture (Prop.~\ref{prop:mixture}) & $s = 1.0,\ Q = 1024$ & $1.000000$ & $R - 4s/\pi^2 = \mathbf{0.499116}$ & Approaches $1/2$ (mid $s$) \\
Mixture (Prop.~\ref{prop:mixture}) & $s = 10.0,\ Q = 1024$ & $10.000000$ & $R - 4s/\pi^2 = \mathbf{0.491192}$ & Approaches $1/2$ (large $s$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Performance of one-period witnesses across \texorpdfstring{$Q \in [2, 10^{10}]$}{Q from 2 to 10 billion}}

Table~\ref{tab:windows} and Figure~\ref{fig:one-period-witnesses} compare all four certified one-period witnesses from Section~\ref{sec:oneperiod} on a pure damped cosine $C(t) = V e^{-\gamma t}\cos(\omega t)$ (ratios are independent of $V$).

\begin{table}[ht]
\centering
\caption{Certified fraction of the sharp asymptotic clean-clock cost $2V\omega^2/\gamma$ recovered from a single period $T = 2\pi/\omega$ of $C(t) = V e^{-\gamma t}\cos(\omega t)$. Proposition~\ref{prop:halfwindow} uses two past lags $\lambda \in \{0, U/2\}$; optimizing Rodgers's linear formula \cite[Eq.~(1.3)]{Rod26} over $x = \omega t > 0$ gives $14.73\%$ at $Q = 2$ (overtaken by Proposition~\ref{prop:halfwindow} at $Q \approx 3.9$) and $0.70800\%$ at $Q = 100$ ($x \approx 1.15334$).}\label{tab:windows}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrrl@{}}
\toprule
$Q = \omega/\gamma$ & Clipped \eqref{eq:clipped} & Simple \eqref{eq:simple} & Sharpened \eqref{eq:improved} & Half-win.\ \eqref{eq:halfwindow} & Best witness here \\
\midrule
$2$ & $0$ & $0$ & $0$ & $\mathbf{0.018695}$ & $\mathbf{1.87\%}$ (positive at $Q = 2$) \\
$5$ & $0$ & $0$ & $0$ & $\mathbf{0.158328}$ & $\mathbf{15.83\%}$ \\
$10$ & $0$ & $0$ & $0$ & $\mathbf{0.311108}$ & $\mathbf{31.11\%}$ \\
$20$ & $0$ & $0.030482$ & $0.091607$ & $\mathbf{0.437320}$ & $\mathbf{43.73\%}$ \\
$50$ & $0.112243$ & $0.249828$ & $0.329479$ & $\mathbf{0.537306}$ & $\mathbf{53.73\%}$ (beats Dechant's $50\%$) \\
$100$ & $0.326398$ & $0.387801$ & $0.457384$ & $\mathbf{0.575658}$ & $\mathbf{57.57\%}$ (vs.\ Rodgers: $0.7080\%$) \\
$1{,}000$ & $\mathbf{0.769609}$ & $0.570692$ & $0.599334$ & $0.612597$ & $\mathbf{76.96\%}$ \\
$10{,}000$ & $\mathbf{0.916577}$ & $0.605465$ & $0.615082$ & $0.616424$ & $\mathbf{91.66\%}$ \\
$10^6$ & $\mathbf{0.987875}$ & $0.615850$ & $0.616833$ & $0.616846$ & $\mathbf{98.79\%}$ \\
$10^{10}$ & $\mathbf{0.999719}$ & $0.616840$ & $0.616850$ & $0.616850$ & $\mathbf{99.97\%}$ (exact limit $1.0000$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Continuum binary-ring diffusion collapse versus \texorpdfstring{Theorem~\ref{thm:psd}}{Theorem 1} stability}

Discretizing the circle diffusion $L = \omega\partial_\theta + \gamma\partial_\theta^2$ ($\omega = 1$, $\gamma = 1/Q$) on grids $N = 512 \cdot 4^j$ ($j = 0, \dots, 5$, i.e., $N \in \{512, \dots, 524{,}288\}$) with spacing $\Delta\theta = 2\pi/N$, rates $(1/Q)/(\Delta\theta)^2 \pm 1/(2\Delta\theta)$, and half-shifted binary readout $\sgn(\cos\theta)$ demonstrates the sharp separation between Dechant \cite[Eqs.~(25)--(26)]{Dec23} ($\sigma_{\mathrm{Dech}} = \frac{1}{2}(S(1) - D_0)$ with $D_0 = -2C'(0^+)$) and Theorem~\ref{thm:psd} ($\sigma_{\mathrm{Thm\,1}} = \frac{\pi^2}{8}(S(1) - 2C_0)$). For the exact continuum series \eqref{eq:circle_psd} at $\nu = \omega = 1$ truncated at $|k| \le 49{,}999$, the omitted odd-harmonic tail obeys the explicit analytic bound
\[
  \sum_{\substack{|k| \ge 50{,}001\\ k\text{ odd}}} \frac{8 Q}{\pi^2\big(k^4 + Q^2(k - 1)^2\big)}
  \le \frac{16 Q}{3\pi^2(49{,}999)^3},
\]
which at $Q = 100$ is below $4.4 \times 10^{-13}$ (giving continuum $S(1) = 81.063483150913 \pm 7\times 10^{-13}$ and Theorem~\ref{thm:psd} lower bound $94.291289571113 \pm 7\times 10^{-13}$ against exact $\sigma = 100$).

\begin{table}[ht]
\centering
\caption{Selected grids from the 36-row certified continuum sweep. As $N \to \infty$, $D_0$ diverges linearly with $N$, driving Dechant's bound to $-\infty$, while Theorem~\ref{thm:psd} converges to $+94.291$ at $Q = 100$ (continuum $S(1)/\sigma = 0.810635 \to 8/\pi^2 \approx 0.810569$ as $Q \to \infty$).}\label{tab:diffusion}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
Grid $N$ & $Q$ & Exact $\sigma$ & $S(1)$ & Short-time $D_0$ & Dechant \cite[Eqs.~(25)--(26)]{Dec23} & Theorem~\ref{thm:psd} \\
\midrule
$512$ & $100$ & $116.4719$ & $81.0651$ & $2.0751$ & $+39.495$ & $\mathbf{+94.293}$ \\
$8{,}192$ & $100$ & $100.0491$ & $81.0635$ & $33.2009$ & $+23.931$ & $\mathbf{+94.291}$ \\
$32{,}768$ & $100$ & $100.0031$ & $81.0635$ & $132.8037$ & $\mathbf{-25.870}$ (vacuous) & $\mathbf{+94.291}$ \\
$524{,}288$ & $100$ & $100.0000$ & $81.0635$ & $2{,}124.8592$ & $\mathbf{-1{,}021.898}$ (vacuous) & $\mathbf{+94.291}$ \\
$524{,}288$ & $2$ & $2.0000$ & $1.7511$ & $106{,}242.9615$ & $\mathbf{-53{,}120.605}$ (vacuous) & $-3.556$ ($S(1) < 2C_0$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{GPU frontier search (\texorpdfstring{$1{,}048{,}576$}{1,048,576} evaluations) and six-unit stylized clock control}

To probe whether driven Markov networks exceed the intercept $1/2$ inside $[0.5, 2.316922]$, we ran a seeded GPU search across four structured network families ($8$-state rings, $10$-state chorded rings, $12$-state ladders, and $16$-state counters) at eight entropy scales $\sigma \in \{0.0015, 0.01, 0.1, 1, 3, 10, 30, 100\}$, performing $1{,}048{,}576$ candidate evaluations parameterized by exact stationary weights $\pi$, symmetric traffic edges, and conserved directed cycles ($1{,}048{,}546$ accepted after strict conditioning and resolvent-energy filters; $30$ filtered). All $32$ stored finalists (one per family and cost scale) were certified with $384$-bit interval arithmetic and corroborated independently at $50$-digit precision (maximum discrepancy $4.26 \times 10^{-14}$ and maximum energy residual $1.94 \times 10^{-50}$):
\begin{itemize}
\item \emph{Maximum observed intercept ($1{,}048{,}546$ accepted runs):} $R - \frac{4}{\pi^2}\sigma = \mathbf{0.49843253575546504} < 0.5$ ($8$-state ring, $\sigma = 0.0015$, $R = 0.49904046$).
\item \emph{Stored finalists at $\sigma = 0.01$ and $\sigma = 0.1$:} $8$-state ring ($0.495640$, $0.467260$), $12$-state ladder ($0.494829$, $0.459458$), $10$-state chorded ring ($0.494230$, $0.458974$), and $16$-state counter ($0.493069$, $0.457288$)---all strictly below $1/2$.
\item \emph{Caveat.} A finite numerical search maps achievable points only and cannot certify the global supremum; proving or disproving $C_* = 1/2$ remains Conjecture~8.1 below.
\end{itemize}

As a stylized biophysical control (inspired by hexameric phosphorylation cycles, with synthetic dimensionless rates and no fit to experimental data), we certified a six-unit cyclic ladder stepping through levels $0, 1, \dots, 6$ and $6, 5, \dots, 0$ (both endpoints repeated on the two branches), with each level repeated for $m \in \{1, 2, 4, 8, 16\}$ sub-stages ($N = 14m$ states total), uniform forward/backward rates $(1 \pm \beta_{\mathrm{hex}})/(2\beta_{\mathrm{hex}}\sin(2\pi/N))$ at bias $\beta_{\mathrm{hex}} \in \{0.2, 0.6, 0.95\}$, and readout $f = \text{level}/3 - 1 \in [-1, 1]$ ($V = 4/9$). Across all $15$ certified operating points, every point strictly obeys Theorem~\ref{thm:psd}; for instance at $m = 16$, $\beta_{\mathrm{hex}} = 0.95$ ($Q = 67.7319$), $\sigma = 130.6257$, $S(1) = 29.2781$, and $D_0 = 0.2234$, where Theorem~\ref{thm:psd} yields $(\pi^2/8)(29.2781 - 2 C_0) \approx 30.4036$ (certified lower bound $\ge 30.4035$, which is $2.09\times$ Dechant \cite[Eqs.~(25)--(26)]{Dec23}'s $14.5273$) without requiring $D_0$.

\subsection{Scope and boundaries of inference}

Theorems~\ref{thm:psd}--\ref{thm:borel} and Proposition~\ref{prop:halfwindow} are exact population inequalities for instantaneous state observables in a certified interval $[f_{\min}, f_{\max}]$ generated by stationary time-homogeneous all-even Markov processes. In experimental practice, finite-trajectory sampling error, unmodeled sensor filtering (memory in the detector), unknown dynamic range, external periodic driving, or hidden time-odd inertial/reactive variables (Theorem~\ref{thm:scope}) modify the physical interpretation and require separate error propagation (facilitated for Proposition~\ref{prop:halfwindow} by its affine fixed-coefficient certificate).

\section{Open questions and conjectures}\label{sec:open}

\begin{conjecturemain}
For every finite irreducible stationary all-even Markov jump chain, bounded real readout $f \in [-1, 1]$, and $\omega > 0$, we conjecture that the global lower line of Proposition~\ref{prop:mixture} is exact:
\[
  \frac{\omega S(\omega)}{2} \le \frac{4}{\pi^2}\frac{\sigma}{\omega} + \frac{1}{2}, \qquad \text{i.e., } C_* = \frac{1}{2}.
\]
\end{conjecturemain}
\noindent\emph{Why it matters:} Resolving whether $C_* = 1/2$ (currently analytically bracketed in $[0.5, 2.316922]$, with empirical maximum observed score $0.498433$ across $1{,}048{,}546$ accepted samples) would yield the single sharpest finite-dissipation spectral bound across all scales from equilibrium to high-coherence clocks.

\medskip
\noindent\textbf{Open Question 8.2 (Exact concave finite-cost frontier $F(s)$).}
The frontier $F(s) = \sup_{\sigma/\omega = s}\omega S(\omega)/2$ is concave on $[0, \infty)$ (Proposition~\ref{prop:concave}) and satisfies $\frac{1}{2} + \frac{4}{\pi^2}s \le F(s) \le C_0 + \frac{4}{\pi^2}s$. If Conjecture~8.1 fails at some intermediate $s > 0$, what is the exact concave curve $F(s)$ and what is the smallest state count $N$ (if any network exceeds the lower line) achieving $R > \frac{1}{2} + \frac{4}{\pi^2}s$?
\emph{Why it matters:} Any network strictly exceeding $\frac{1}{2} + \frac{4}{\pi^2}s$ would reveal a genuinely non-additive finite-cost interference mechanism unreachable by equilibrium-plus-asymptotic-clock mixtures.

\medskip
\noindent\textbf{Open Question 8.3 (Optimal finite-$Q$ one-period functional envelope).}
For clean damped cosines $C(t) = V e^{-\gamma t}\cos(\omega t)$ observed solely on $[0, T]$ within the all-even Markov class at fixed feasible variance $V \in (0, 1/2)$ and quality factor $Q = \omega/\gamma > 0$, what is the exact dimensionless infimum $\inf(\sigma/\omega)$ as a function of $(V, Q)$, bridging Proposition~\ref{prop:halfwindow} ($31.11\%$ of $2VQ$ at $Q = 10$, $53.73\%$ at $Q = 50$) to Theorem~\ref{thm:oneperiod}'s asymptotic law $2VQ$?
\emph{Why it matters:} Determining the exact finite-$Q$ envelope would tighten model-free dissipation estimates for moderate-coherence biological and physical oscillators where asymptotic $Q \to \infty$ bounds leave measurable headroom.

\medskip
\noindent\textbf{Open Question 8.4 (Minimal state count for near-saturation of the clean-clock cost).}
By Corollary~\ref{cor:fixedV}, fixing the stationary variance $V \in (0, 1]$ alone cannot raise the optimal leading coefficient $\pi^2/8$ of Theorem~\ref{thm:psd} for arbitrary line shapes. For a clean damped cosine with prescribed $(V, Q)$ and tolerance $\varepsilon > 0$, what is the minimal state count $N_{\min}(Q, V, \varepsilon)$ of a finite all-even Markov jump chain that reproduces $C(t) = V e^{-\gamma t}\cos(\omega t)$ on $[0, T]$ (or within normalized covariance error $\sup_{t \in [0, T]} |C(t) - V e^{-\gamma t}\cos(\omega t)|/V \le \varepsilon$) at dissipation $\sigma \le (1 + \varepsilon)\,2V\omega^2/\gamma$?
\emph{Why it matters:} Pinning down $N_{\min}(Q, V, \varepsilon)$ connects thermodynamic efficiency directly to biochemical network complexity, revealing how many internal kinetic states a molecular clock needs to approach the fundamental single-signal cost limit.

\medskip
\noindent\textbf{Open Question 8.5 (Joint multi-harmonic two-point spectral bounds).}
Given the two-point PSD $S(k\omega)$ evaluated on a finite harmonic set $k \in \{1, \dots, K\}$ of a single bounded readout $f \in [-1, 1]$, when does a joint multi-frequency field inequality strictly improve upon $\max_{1 \le k \le K} \text{Thm.~\ref{thm:psd}}(k\omega)$ and the one-period witnesses of Section~\ref{sec:oneperiod} for non-sinusoidal periodic waveforms?
\emph{Why it matters:} Real molecular and electronic clocks produce pulsatile or asymmetric waveforms whose harmonic amplitude ratios encode phase coherence beyond any single spectral peak.

\medskip
\noindent\textbf{Open Question 8.6 (Population inversion under sensor filtering and finite-sample minimax bounds).}
When the observed scalar signal $Y_t = (K * f(X))_t + \xi_t$ passes through a known causal linear filter $K$ (nonzero transfer on the measured frequency band) with independent additive noise $\xi_t$ of known spectrum, how sharply can Theorems~\ref{thm:psd}--\ref{thm:oneperiod} and Proposition~\ref{prop:halfwindow} be inverted at the population level, and what minimax finite-sample confidence lower bounds on $\sigma$ hold from a single trajectory of duration $T_{\mathrm{obs}}$ under explicit mixing or spectral-resolution assumptions?
\emph{Why it matters:} Separating exact filtered-population inversion from finite-sample statistical error is the decisive bridge to deploying single-signal thermodynamic bounds directly on live-cell microscopy and single-molecule time series.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

{\raggedright\raggedbottom

}
\end{document}